\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{RGB}{28,44,71}
\definecolor{accent}{RGB}{1,92,92}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={From three determinants to one in finite-field tensor isomorphism},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Prime-sided cubes, character tests and polynomial-time reductions},
bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Ord}{\mathsf{G}}
\newcommand{\Spc}{\mathsf{S}}
\newcommand{\Prod}{\mathsf{P}}
\newcommand{\Double}{\mathsf{R}}
\newcommand{\Det}{\mathcal D}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexpaper}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries From three determinants to one\\[3pt]
in finite-field tensor isomorphism\par}
\medskip
{\large\color{accent}Prime-sided cubes and simultaneous character tests\par}
\end{center}

\begin{abstract}
Given two trilinear forms, can one replace three determinant-one conditions on their changes of variables by an ordinary tensor isomorphism test? We reduce the question in each fixed characteristic to eliminating the single equation
$\det g_1\det g_2\det g_3=1$
on cubes of prime side coprime to the field unit order. The reduction extends to dense tensors of arbitrary input order with independent slots. The output cubes have scalar pair adjoints over every extension, and every contraction in every slot is singular. We use a polynomial number of nonadaptive tests combined by conjunction. Ordinary comparison admits conjunctive packing, giving an equivalence of many-one reduction questions. We do not eliminate the last equation in general.

A separate transformation over every field preserves the entire set of determinant triples up to an invertible integral change of characters. It works simultaneously over all extension fields, preserves the triples exactly for cubic input and has linear side growth in that case. We determine the additional automorphism factors and the multiplicity of each comparison.

For varying characteristic we give a reduction with one additional determinant equation and prove sufficient arithmetic conditions for the product alone. We determine the optimal number of homogeneous character tests on abstract profiles modulo the forced scalar subgroup. These bounds distinguish the cost of separating determinant cosets from the cost of representing the tests by tensors.
\end{abstract}

\tableofcontents

\section[Main results]{The last determinant equation}\label{sec:main}

Let $T,T'$ be trilinear forms in three ordered vector spaces of positive dimensions $n_1,n_2,n_3$. A comparison consists of three invertible matrices over the coefficient field satisfying
\begin{equation}\label{eq:sub}
 T'(g_1x_1,g_2x_2,g_3x_3)=T(x_1,x_2,x_3).
\end{equation}
We ask whether such a comparison exists. Write $\Ord$ for the ordinary decision and $\Spc$ for the decision with $\det g_i=1$ for each $i$. For a pair of cubes, write $\Prod$ for the decision with
\begin{equation}\label{eq:product}
 Z(g):=\det g_1\det g_2\det g_3=1.
\end{equation}
Write $\Double$ for the decision with both \eqref{eq:product} and $\det g_1=1$ on the same comparison. A cube has three equal dimensions. It need not have any symmetry under permutations of its slots.

The special-linear versus general-linear question appears in Chen, Grochow, Qiao, Tang and Zhang~\cite[Open Question 1.9]{cgqtz}. We study its decision version over explicit finite fields with independent maps in the three slots. We keep the input field in the output and ask for a deterministic polynomial-time many-one reduction. In particular, an ordinary decision returns one bit. An algorithm that returns a particular comparison or the full stabilizer is a stronger resource than is given here.

It is easy to absorb two determinant conditions on some cubes. Over $k=\FF_q$ put $M=q-1$. If a cube has side $N$ coprime to $M$, the map $u\mapsto u^N$ permutes $k^\times$. A witness of \eqref{eq:product} then becomes a witness for $\Spc$ by scaling the slots by the unique $N$th roots of the inverse determinants. The product of the roots is one. This argument does not explain why a restriction to these sides could suffice for inputs of unrelated dimensions and arbitrary divisibility.

\subsection{A restricted target}

Use the following class $\mathcal C$ of cube pairs over an explicit finite field. Conditions on the individual tensors apply to both members.
\begin{enumerate}
\item The common side is a prime $N$ with $\gcd(N,M)=1$.
\item Each tensor is concise. In each slot, contraction is injective as a map from that slot into bilinear forms on the remaining two slots.
\item Every pair adjoint is scalar over every field extension. For example for slots one and two the only pairs $(P,Q)$ satisfying
\[
 B(Px,y,z)=B(x,Qy,z)\quad\text{for all }x,y,z
\]
are $(cI,cI)$. The same applies to both other choices of slots.
\item Every contraction of one argument is singular as a square matrix, over every extension of the input field.
\end{enumerate}
These conditions put an ordinary comparison problem on a class of tensors without nonscalar pair adjoints or nonsingular slices to single out. They are promises on constructed instances. Our reductions never require an algorithm for recognizing the last condition on arbitrary input.

\begin{thm}[Prime-sided reduction]\label{thm:main}
Fix a prime $p$ and allow all explicit finite fields of characteristic $p$.
\begin{enumerate}
\item Every $\Spc$ instance reduces to a conjunction of polynomially many $\Prod$ instances in $\mathcal C$. The construction takes deterministic polynomial time in the bit length of the dense input, including the field description. All instances use the original field and are constructed before receiving any answers.
\item There is a polynomial-time many-one reduction of $\Spc$ to $\Ord$ over these fields if and only if there is one from $\Prod$ on $\mathcal C$ to $\Ord$. Both reductions in this equivalence are required to keep the field unchanged.
\end{enumerate}
The same conclusions hold for deciding whether an arbitrary prescribed triple of nonzero determinants occurs on one comparison.
\end{thm}

The first conclusion is a conjunction reduction. The equivalence in the second conclusion uses a single many-one reduction for each of the restricted instances and then combines \emph{ordinary} decisions. We do not claim to have converted a conjunction of product tests into one product test. The number of tests matters even when all input dimensions coincide.

For comparison, $\Ord$ reduces to $\Spc$ without any restriction on the characteristic. Extend each slot by one unused coordinate. An original comparison extends to the padded spaces with a freely adjustable determinant in each slot. Conversely a padded comparison identifies the three radicals, hence induces a comparison on the quotient by each radical. The old radicals have equal dimensions on corresponding sides, so isomorphisms on the quotient lift to ordinary comparisons on the original spaces. This works for nonconcise input as well.

\subsection{All fields and all three determinants}

For a field $k$ and any extension $K/k$ let
\[
 \Det_K(T,T')=
 \{(\det g_1,\det g_2,\det g_3):g\text{ satisfies \eqref{eq:sub} over }K\}.
\]
If $U$ is an integer matrix and $v$ a tuple of units, write
$(Uv)_i=\prod_j v_j^{U_{ij}}$. This multiplicative notation is used when $v$ has entries in the multiplicative group, and is extended to sets by taking images. Put $l=\lcm(n_1,n_2,n_3)$.

\begin{thm}[All-field transport]\label{thm:all}
Over any field there is a polynomial-size construction of two cubes $B,B'$ of common side $N$ divisible by $l$, and a matrix $U\in\GL_3(\ZZ)$, such that
\begin{align}
 (1,1,1)U&=(l/n_1,l/n_2,l/n_3),\label{eq:primitive}\\
 \Det_K(B,B')&=U\Det_K(T,T')\qquad(K/k\text{ arbitrary}).\label{eq:profiles}
\end{align}
The cubes satisfy conditions 2--4 above. If the input is a cube one can take $U=I$ and $N=O(n_1)$. The construction uses copies of entries and constants, and $U$ depends only on the format.

Over a finite field the number of comparisons at each determinant triple is multiplied by one explicit positive integer depending on the construction and the field. Over an arbitrary extension the corresponding statement is a product parametrization of comparison sets, compatible with composition.
\end{thm}

The distinction between the theorems is important. In Theorem~\ref{thm:all} one can preserve the entire determinant profile with a single cube. Requiring divisibility by $l$ facilitates this. In Theorem~\ref{thm:main} we generally use several cubes, each designed to test a single character. We can then arrange prime side.

\subsection{Unrestricted characteristic}

Define
\begin{equation}\label{eq:ab}
 a=\gcd(n_1,n_2,n_3),\qquad
 b=\frac{\gcd(n_1n_2,n_1n_3,n_2n_3)}{a},
 \qquad d=\gcd(b,M).
\end{equation}
Here $a\mid b$. At each prime the valuations of $a,b,l$ are the three valuations of the dimensions in nondecreasing order. In particular $l$ can be much larger than the side lengths while still being bounded by their product.

\begin{thm}[Variable characteristic]\label{thm:var}
For arbitrary explicit finite fields, $\Spc$ reduces deterministically in polynomial time to a conjunction of $\Double$ tests. All target tensors satisfy conditions 2--4, and on these constructed pairs the $\Double$ and $\Spc$ answers agree. One may instead use only $\Prod$ tests in $\mathcal C$ in any of the following cases.
\begin{enumerate}
\item If $d=1$, a single such test suffices.
\item If for every prime $\ell\mid d$ the power $\ell^{v_\ell(M)}$ is polynomially bounded in the input length, a polynomial number of tests suffices.
\item More generally, allow exceptions to the preceding size bound if, for each exceptional prime, one dimension is logarithmic in the input length and at least one of the two other dimensions is coprime to that prime.
\end{enumerate}
If two dimensions are logarithmic, a single $\Prod$ test in $\mathcal C$ suffices without any arithmetic hypothesis.
\end{thm}

Quantitative bounds such as logarithmic dimension and polynomial size have fixed constants. No factorization assumption on a large field order is used. The primes dividing $d$ can be found by trial division on the dimensions, and their valuations in $M$ can be computed directly.

\subsection{Separating determinant profiles}

Here is a common bound for the number of tests in the conjunctions. With $A=\gcd(a,M)$ it is
\begin{equation}\label{eq:cost}
 1+\sum_{\ell\mid d\ {\rm prime}}
 (1+v_\ell(M))\,\ell^{v_\ell(A)+v_\ell(d)} .
\end{equation}
For fixed characteristic we can sharpen this bound. The relevant finite abelian group is
\[
 Q=C_M\times C_d\times C_A,
\]
where $C_s$ denotes a cyclic group of order $s$. For each $\ell\mid M$ let $c_\ell$ be the number of cyclic subgroups maximal under inclusion in the $\ell$-primary component $Q_\ell$. A cyclic group counts as one. Put
\begin{equation}\label{eq:cover}
 c(Q)=\max\big(\{1\}\cup\{c_\ell:\ell\mid M\}\big).
\end{equation}

\begin{thm}[Number of homogeneous tests]\label{thm:probes}
In Theorem~\ref{thm:main} the number of product tests can be taken to be $c(Q)$. The list can be constructed deterministically in polynomial time. In the abstract model where the input is an empty set or an unknown coset in $Q$ and each test asks whether the input meets the kernel of one chosen character, $c(Q)$ is optimal even for adaptive deterministic testing of membership of the identity.
\end{thm}

The lower bound in this theorem concerns access to a coset through its answers. It does not restrict an algorithm examining the tensor entries. We will also give a formula for $c_\ell$ and give sharper examples for repeated dimensions.

\subsection{Proof structure}

The constructions have three parts. First we represent named multilinear constraints by a single cube. Extra symmetries introduced in this step must have controlled determinants in \emph{each} slot. We arrange this by a cycle of six vector spaces for each index in an auxiliary list. The individual comparisons will be determined in full. This yields Theorem~\ref{thm:all}.

Second we compute the quotient by the unavoidable slot scalars. The part of this quotient involving the two smaller Smith factors can be enumerated in time polynomial in the dimensions. The remaining cyclic factor can be exponentially large. Homogeneous equations allow its exponents to be normalized without enumerating it.

Third we implement each test. In fixed characteristic, Frobenius on matrices allows large exponents to be represented by bounded weights. For unrestricted characteristic we use equations between one-dimensional spaces to represent large exponents on auxiliary scalars. This requires care, since the determinant of a large unknown matrix is precisely what we are trying to constrain.

\section[Connections]{Related work and the scope of the reduction}\label{sec:related}

\subsection{Equivalence of arrays and of systems}

The use of one object to encode a system of linear maps has roots in the representation theory of quivers and in comparisons of matrix problems. Belitskii and Sergeichuk~\cite{bs} discuss reductions in that setting. Futorny, Grochow and Sergeichuk~\cite{fgs} establish the universality of three-dimensional array equivalence for systems of tensors of order at most three over arbitrary fields. Their theorem is especially relevant here. If one forgets determinants, our use of named systems has exactly this sort of input and output.

Grochow and Qiao~\cite{gq1} develop polynomial-time reductions among problems on groups, tensors, algebras and polynomial forms. Their linear-length reductions~\cite{gq4} address the size cost of tensor constructions and include precise control of permissible changes of basis. Preserving linear growth can make the difference between a useful and an ineffective reduction after passage from dimensions to orders of finite groups. Recent work on finite groups of class two provides further context for this distinction~\cite{sun,giqs}.

The additional requirement here concerns the maps in a comparison. An equivalence of decision problems can allow an unconstrained auxiliary matrix block. Even a single free diagonal entry in that block can make a prescribed determinant on the output automatic. Conversely, a block forced to repeat a matrix can raise its determinant to a power that destroys some information over the ground field. We compute all diagonal actions, as well as possible maps between different summands. Our auxiliary cycles are arranged so that their two determinants in each slot cancel before any arithmetic on the field is used.

\subsection{The subgroup question}

Chen et al.~\cite{cgqtz} organize orbit comparison according to the acting group and the tensor representation. Their Question 1.9 concerns containment and equality of complexity classes associated to special-linear and general-linear actions. We use the question to motivate a concrete uniform problem for dense three-tensors. We state the field and reduction convention explicitly because an unrestricted change of field, a restriction on dimensions or a different notion of reduction would alter the conclusion.

The determinant-one duality in~\cite{duality} changes a dimension by passing to a complementary subspace and tracks a determinant character. It supplies a different way to change format. Our reduction changes all three dimensions at once and keeps the entire profile on the base field and every extension. There is no hypothesis that an input flattening has full rank. The new side is chosen by the divisibility needs of the character calculation.

The special-linear group also occurs in invariant theory. For example, the product of determinants on a stabilizer plays a role in the study of fundamental invariants by B\"urgisser and Ikenmeyer~\cite{bi}. The action of two special-linear groups on tuples of matrices occurs in work of Derksen and Makam~\cite{dm}. Tensor scaling and null-cone membership are studied in~\cite{bgoww}. The orbit of a rational point over a finite field, the orbit over an algebraic closure, and an orbit closure are three different objects. Our tests ask for an actual point of a transporter over the specified field. No criterion for equality of orbit closures is invoked.

\subsection{Information carried by a stabilizer}

Brooksbank, Maglione and Wilson~\cite{bmw1,bmw2} study intrinsic algebras attached to tensors and the relationship of these algebras to automorphisms, derivations and isomorphisms. We use a simple consequence of having very small two-slot symmetries. By passing to a rational function field, that property bounds even the noninvertible pair adjoints. The resulting class of examples can have large stabilizers because all three slots may still move together.

Several other ways of simplifying comparison are relevant for interpreting the restrictions. A fixed list of ordered matrices, with only the two changes of basis on their source and target, gives a matrix tuple problem as in Qiao and Sun~\cite{qs}. Fixing the number of slices while allowing changes of slice basis leads to a different question, including the extension-field problem in~\cite{extensions}. In our constructions the labels serve to force equations, but the input dimension represented in each of the three output slots can grow. The transference of a determinant profile to every extension does not compute which extension degrees give a nonempty profile.

For finite fields, Grochow, Qiao and Tang~\cite{gqt} and Li et al.~\cite{llqtw} treat average-case questions for isomorphism. The present arrays have deliberately large spaces of singular slices, and the dimension inequalities below are worst-case inequalities. We need them for every assignment to the entries of the original instance, including an identically zero tensor.

The preprints~\cite{signed,maximum} give signed counting and unique maximum certificate results for tensor comparison with determinant constraints. Those results motivate tracking counts alongside decisions. We obtain exact factors for counts by displaying all comparisons of our output tensors. This is a relative counting identity. It does not assume an algorithm for evaluating either count.

\subsection{Arithmetic of characters}

Smith normal form is a natural tool for monomial maps of tori and their finite subgroups. See Stanley~\cite{stanley} for the underlying integer identities and B\"urgisser et al.~\cite{torus} for algorithmic invariant theory of torus actions. We use a rank-two scalar map whose Smith factors have a simple expression in the input dimensions. The algorithm needs integer arithmetic on these dimensions and on $q-1$. All uses of cyclic coordinates in the proofs will be converted into statements about integer exponents on the original group of units.

Covers of finite groups and enumeration of cyclic subgroups are classical subjects. See, for example, Lucchini and Garonzi~\cite{lg}, Lima, Bastos and Rog\'erio~\cite{lbr}, T\'oth~\cite{toth} and T\u{a}rn\u{a}uceanu~\cite{tarn}. The cover used here has a particular operational meaning. It tells us how many questions of one fixed kind suffice to rule out all negative cosets. We give the argument for that meaning, including the converse with adaptive questions, in Section~\ref{sec:optimal}.

\section[Spaces and maps]{Representing equations by named spaces}\label{sec:systems}

\subsection{Data and conventions}

A system has a finite list of names $a$ with specified positive dimensions $n_a$. On either side of a comparison there is a based vector space $V_a$ of that dimension for each name. A term is a multilinear form with an ordered list of arguments, each of which is $V_a$ or $V_a^*$ for some $a$. Repetitions of a name are allowed. A comparison consists of an invertible map $g_a$ for each name. The change on a dual argument is $g_a^{-t}$ in the corresponding dual bases. For each term the target form on changed arguments must equal the source form. The lists of terms, names and signs agree on the two sides.

We use the bit length of dense arrays and explicitly listed spaces. In particular a dimension specified solely by a binary integer and exempted from all input size charges is not allowed. A term of bounded order on spaces of polynomial dimension has polynomially many entries. Over a general field our constructions of arrays will use just copying and prescribed constants, except when we specify separate changes of basis. Over a finite field we use $q=p^f$ with a polynomial basis, for example from a monic irreducible of degree $f$ over $\FF_p$. Arithmetic, including inverses and powering by binary exponents, has deterministic bit cost polynomial in $\log q$ and the bit lengths of the exponents~\cite{ln,gg}. The field specification is part of the promised input.

\begin{lem}[Normalizing terms]\label{lem:terms}
A list of named terms of bounded order can be replaced by trilinear terms with signs. On each resulting pair of systems there is a bijection of comparisons with the original comparisons, over every field extension. The added names may all be given zero determinant weights. The construction has polynomial size.
\end{lem}

\begin{proof}
Introduce a based line $L$ and the bilinear map $L\times L\to L$ given by multiplication in the displayed basis. A bilinear map into any space is encoded as a trilinear form by pairing its output with a dual variable. Thus the map on $L$ must be multiplication by a unit $\lambda$ satisfying $\lambda^2=\lambda$. This forces $\lambda=1$. Multiply terms of order below three by successive scalar arguments from $L$ until their order is three. A specified vector in a space is represented by evaluation of the dual variable on that vector, with two such scalar arguments.

For higher order use auxiliary spaces for tensor products. For example introduce a name $C$ with the basis of $U\otimes V$ and impose the trilinear term
\[
 (u,v,\gamma)\longmapsto\gamma(u\otimes v),
 \qquad \gamma\in C^*.
\]
Here $U,V$ may each already be signed occurrences of names. Evaluation on all dual vectors forces the comparison on $C$ to send every pure tensor to the tensor of the assigned images. Pure tensors span, so this map exists and is unique. In the original term combine the two arguments into one argument on $C$, using the same coefficients. Successive combinations finish the reduction. All added dimensions are bounded by products of bounded numbers of input dimensions. The forced maps respect identity and composition by construction.
\end{proof}

An endomorphism to be carried by conjugation, a subspace that must be matched and an ordered family of bilinear maps can thus all be imposed. For a subspace use a name for it and a linear inclusion into the ambient space. The image condition is necessary by commutativity of the arrow, and when it holds the map on the subspace is forced. If an anchor is fixed as a vector, the equation is stronger than matching its span.

\subsection{Equations on units}

Later we need to represent an unknown unit without choosing a generator of the multiplicative group of the field. A fresh line whose comparison is multiplication by that unit does this. A trilinear term on two lines and the dual of a third, with coefficient one, forces
\[
 \lambda_3=\lambda_1\lambda_2.
\]
The input lines may be the same name. Taking the output to be the fixed line $L$ gives inversion. Consequently multiplication, inversion and repeated squaring realize a monomial of binary integer exponents by a list of polynomial length in their bit lengths. Equality to one can be enforced by identifying the last map with a map to the fixed line. Equality to a specified $c\ne0$ can be enforced by marking the source basis vector and $c$ times the target basis vector. Given values for the original variables all the intermediate maps are uniquely determined.

This observation distinguishes an exponent on a line from an exponent on a matrix determinant. A line is already a one-dimensional representation. To apply the same construction to $\det g$ one would first need a line bearing that action. Describing a high-dimensional exterior power by its universal property alone does not bound the size of a named system. We return to this cost in Section~\ref{sec:large}.

\subsection{The required control on comparison sets}

Write $\Tr_K(\mathcal A,\mathcal A')$ for the system comparisons over $K$. In particular $\Tr_K(\mathcal A,\mathcal A)=\Aut_K(\mathcal A)$. Matrices act from source to target and products are composed from right to left. Given three rows of integer weights $w_{ia}$ define
\begin{equation}\label{eq:weights}
 \chi_i(g)=\prod_a(\det g_a)^{w_{ia}},\qquad i=1,2,3.
\end{equation}
For negative exponents the inverse determinant is used. We charge the weights in this construction by their absolute values, before introducing any methods for representing large exponents.

\begin{thm}[Comparison sets with three weights]\label{thm:marker}
Fix a format of named systems of bounded order, the weights \eqref{eq:weights} and a positive integer $m$. There is a construction taking each system to a single cube of side $N$ divisible by $m$, the same for all entries of the given format. For every pair of systems and every extension $K$ the full set of cube comparisons is in bijection with
\begin{equation}\label{eq:trk}
 \Tr_K(\mathcal A,\mathcal A')\ \times\
 \{(t_1,t_2,t_3)\in(K^\times)^3:t_1t_2t_3=1\}
 \ \times\ \prod_{j=1}^k (K[s]/(s^{h_j}))^\times .
\end{equation}
Here $k,h_1,\ldots,h_k$ are construction parameters. Composition corresponds to componentwise composition and multiplication. For the indicated parameters the three determinants are
\begin{equation}\label{eq:eight}
 \big(t_i^N\chi_i(g)\big)_{i=1}^3.
\end{equation}
The side and the output length are polynomial in the explicit input size, $m$ and $\sum_{i,a}|w_{ia}|$. All cubes satisfy conditions 2--4 of Section~\ref{sec:main}.
\end{thm}

In \eqref{eq:trk} and in the construction below $k$ is a positive integer, the number of labels per slot. We use $K$ for the working field and specify the ground field separately when necessary. In particular $k$ here is unrelated to the field cardinality. The next four sections prove the theorem. The principal issue is the converse, since a general change of variables on a cube need not preserve any of the summands used to write its coefficients.

\section[Six cycles]{Constructing the enlarged cube}\label{sec:build}

Throughout the construction the slots are numbered $1,2,3$ in cyclic order. The successor of slot three is slot one. We give the spaces bases and keep the orders of summands the same on source and target.

\subsection{Centers and leaves}

First use Lemma~\ref{lem:terms}. Give each argument occurrence of each resulting term its own summand in the corresponding slot. Call it a center. A center of name $a$ and sign $+$ is a copy of $V_a$, and one of sign $-$ is a copy of $V_a^*$. Use each term on its own triple of centers and call the sum of these terms $T_0$, extended by zero on all other blocks. Enlarge the center list with unused centers until both signs of every name occur in each slot. Keep the fixed scalar name from the lemma even if all original terms already have order three.

For each name join any two centers of opposite signs in distinct slots by a standard evaluation pairing. Call this a center edge. The graph on the centers of one name is connected. In fact a choice of one center of each sign in each slot gives a six-cycle, and any additional vertex is adjacent to a vertex of this cycle. An invertible action respecting each edge must therefore use one matrix for all positive copies and its inverse transpose for all negative copies, once the individual summands have been identified.

For every center $X$ in slot $i$ add at least two leaves in slot $i+1$. Each is a distinct copy of its dual. For every such leaf $Y$ add \emph{two} edges between $X$ and $Y$, both given by the same evaluation. Give every edge, including each of these parallel edges, a different one-dimensional label in the third slot. Thus a label indexed by $e$ stands for one pairing $B_e$ viewed as a form in the other two slots. The value of its coordinate is denoted $z_e$. Distinct copies of the same evaluation will separate possible off-diagonal maps in a comparison.

\begin{lem}[Balancing]\label{lem:balance}
One may choose the leaf counts and add unused labels so that the following three requirements hold.
\begin{enumerate}
\item For each original name $a$, the number of positive copies minus the number of negative copies among all centers and leaves in slot $i$ equals $w_{ia}$. The added names other than the fixed scalar name have signed count zero.
\item Each slot has the same total center and leaf dimension $d_0$, of either prescribed parity.
\item The number of labels in each slot is the same odd integer $k\ge7$.
\end{enumerate}
The number of summands, $d_0$ and $k$ are polynomial in the explicit data and the sum of absolute values of the weights.
\end{lem}

\begin{proof}
Begin with two leaves per center. In slot $i$ one can increase the signed count for a particular name by adding a leaf to a negative center of that name in slot $i-1$. A leaf on a positive center decreases it by one. The choices have no effect on the other slots' center and leaf counts. Hence the correction for each slot and name is bounded by the absolute weight plus the old count of copies. Further leaves of the fixed scalar name can be added individually to bring the three dimensions to the largest current dimension, increased by one if necessary for the prescribed parity. That name will have trivial comparison.

The number of center edges is at most quadratic in the number of centers, and the number of leaf edges is twice the number of leaves. Pick the least odd integer $k\ge7$ at least as large as all three label counts. Fill out each list to that size by adding labels with $B_e=0$. This gives the bounds.
\end{proof}

\subsection{The auxiliary cycle at index \(j\)}

Identify the labels in each slot with $1,\ldots,k$, in a fixed order, and write $(i,j)$ for a label of slot $i$. Shifts in a label index are read cyclically with residues represented by $1,\ldots,k$. For each $j$ attach six new summands, called nodes, of a common dimension $h_j$ to be chosen below. In cyclic order their slots are $1,2,3,1,2,3$. The following table specifies the labels on their edges.
\begin{center}
\begin{tabular}{cccl}
\toprule
Edge& Ordered slots& Label& Pairing\\
\midrule
$1\to2$&$1,2$&$(3,j)$& identity\\
$2\to3$&$2,3$&$(1,j)$& identity\\
$3\to4$&$3,1$&$(2,j)$& identity\\
$4\to5$&$1,2$&$(3,j+1)$& identity\\
$5\to6$&$2,3$&$(1,j+2)$& identity\\
$6\to1$&$3,1$&$(2,j+3)$& $I+J_{h_j}$\\
\bottomrule
\end{tabular}
\end{center}
Here the pairing on an ordered edge with matrix $D$ is $u^t Dv$ in the order shown. The matrix $J_h$ is the single nilpotent Jordan block of size $h$ with its ones above the diagonal. All pairings are perfect, including the last one. Let $P_e$ be the sum of the node pairings with label $e$. Every label, including a label introduced only for padding, now has a nonzero term.

Write $C_i$ for the sum of nodes in slot $i$, $E_i$ for the sum of its centers, leaves and nodes, and $L_i$ for its label space. Put $C=\bigoplus_i C_i$ and $E=\bigoplus_i E_i$. The slot space is $L_i\oplus E_i$. Denote the full trilinear form by $B$ and set $Q_e=B_e+P_e$. In the variables $z_i\in L_i$, $u_i\in E_i$, it is
\begin{equation}\label{eq:full}
 B=T_0(u_1,u_2,u_3)+\sum_e z_e Q_e(u)
       +\prod_{i=1}^3\left(\sum_{j=1}^k z_{(i,j)}\right).
\end{equation}
In particular $Q_e(u)$ means evaluation in the two slots complementary to the slot of $e$. We will also use $Q_e$ as a bilinear form on $E$ with two off-diagonal blocks, one the transpose of the other, and zero elsewhere. On vectors each in a single complementary slot that bilinear form agrees with the indicated pairing, in the appropriate order. We never recover the bilinear form by dividing its value on the diagonal by two.

\subsection{Sizes and separation}

For the divisible side of Theorem~\ref{thm:marker} choose $d_0$ odd. Set
\begin{equation}\label{eq:hj}
 \begin{aligned}
 L&=10(3d_0+3k+m+1), &H&=100kL,\\
 h_j&=H+jL+\eta\,{\bf 1}_{j=1}, &0&\le\eta<m .
 \end{aligned}
\end{equation}
The letter $L$ without subscript here is an integer gap. The side is
\begin{equation}\label{eq:N}
 N=d_0+k+2\sum_{j=1}^k h_j.
\end{equation}
The value at $\eta=0$ is even. Thus the congruence for $\eta$ making $N$ divisible by $m$ has a solution, since $\gcd(2,m)$ divides this value. Choose one in the stated range. All dimensions have polynomial size even when charged by value.

For later use, the separation argument also works if the same nonnegative integer is added to every $h_j$, and if $\eta$ is replaced by any integer in $[0,k)$ when $m=1$. In that case put the common increment into $H$. We can allow even $d_0$ when divisibility by even $m$ is not required.

\begin{lem}[Label ranks]\label{lem:ranks}
Fix one label slot $i$. Different labels in that slot have disjoint row supports and disjoint column supports on the two remaining node sums. The rank of a single nonzero label on those nodes is
\[
 R_{i,j}=h_j+h_{j-a_i},\qquad (a_1,a_2,a_3)=(2,3,1).
\]
The intervals $[R_{i,j},R_{i,j}+3d_0]$ are disjoint as $j$ varies in this slot, and all lie below $4H$. A sum with at least two active labels has rank at least $4H$ on the nodes.
\end{lem}

\begin{proof}
Each node has exactly one neighbor in each other slot. Hence the edges of one fixed slot pair are disjoint perfect pairings of their node spaces. The table gives the shifts and the rank formula. For the separation, take ordinary integer representatives for $j$ and $j-a_i$. Their sums are distinct modulo $k$, since equality would give $2(j-j')=0\bmod k$ and $k$ is odd. Consequently their weighted sums before perturbation differ by at least $L$. In any single rank at most one summand has index one. The perturbation changes a difference by at most $\eta$ and $L-\eta>3d_0$. The same inequality holds for the variant $0\le\eta<k$. Finally
\[
 2H+2kL+2\eta+3d_0<4H.
\]
Ranks add on the disjoint supports, proving the assertion for several labels.
\end{proof}

The use of one large common offset $H$ is helpful here. The intervals distinguish the $k$ single labels, while a sum of any two is outside the entire range. We do not have to distinguish all subsets of the label set by their ranks.

\section[Recovering summands]{Identifying the labels, leaves and center projections}\label{sec:recover}

Consider a comparison $B\to B'$ over any working field $K$. All the following arguments take place over $K$ unless an extension is explicitly indicated. Corresponding summands on the target will carry primes when needed.

\subsection{A quotient detected by rank}

A vector in slot $i$ contracts $B$ to a bilinear form in the two other slots. If the vector belongs to $E_i$, its contraction has rank at most $3d_0+2k$. To see this, delete the label rows and columns. The only surviving term is from $T_0$ and is supported on centers. Restoring the deleted rows and columns adds at most $2k$ to the rank. Conversely any nonzero label part gives rank at least $2H$ on the node spaces by Lemma~\ref{lem:ranks}. Invertible changes on the other two slots preserve rank. Thus every comparison preserves $E_i$.

For $\bar v$ in the quotient of the slot by $E_i$, consider the minimum rank of contraction, restricted to the other two $E$ spaces, among all lifts of $\bar v$. This integer is defined over the working field, and the comparison bijects the sets of lifts and the corresponding ranks. The restriction on the node blocks is the same for every lift. The remaining part has rank at most $3d_0$ since it uses the center and leaf spaces, and there are no mixed terms between them and the nodes. A nonzero multiple of label $j$ thus has minimum rank in $[R_{i,j},R_{i,j}+3d_0]$. Any vector with two or more nonzero label entries has minimum rank at least $4H$. The minimum is used to prove an invariant property of the construction, with no need to compute it.

It follows that the quotient action preserves every label axis with its own index. In the original splitting the comparison in slot $i$ has the form
\begin{equation}\label{eq:triang}
 (z_i,u_i)\longmapsto (D_i z_i,\ A_i u_i+F_i z_i),
 \qquad D_i=\diag(\delta_{(i,1)},\ldots,\delta_{(i,k)}),
\end{equation}
where $A_i$ is invertible and every $\delta_e$ is nonzero. Put $A=\bigoplus_i A_i$ and $F=\bigoplus_i F_i$.
It would be premature to use $D_i$ to identify the original label subspace. The maps $F_i$ are still arbitrary at this stage.

\subsection{The radical of the center terms}

Restrict the comparison to the three $E_i$. The result is
\[
 T'_0(A_1u_1,A_2u_2,A_3u_3)=T_0(u_1,u_2,u_3).
\]
Let $E_0$ denote the sum of the three one-slot radicals of $T_0$ in $E$. It contains every leaf and every node and can also contain center vectors. This last possibility is why one cannot simply identify $E_0$ with the complementary space to the centers. The equality above gives $AE_0=E'_0$.

Fix a label $e$ and put a label basis vector in its slot, with arbitrary vectors from $E$ in the complementary slots. The comparison gives a relation between $Q_e$ and $Q'_e$ with a possible extra contraction of $T'_0$ by $F$ of the basis vector. One radical argument kills this contraction. By bilinearity on the off-diagonal blocks we obtain
\begin{equation}\label{eq:one}
 \delta_e Q'_e(Au,Av)=Q_e(u,v)
 \qquad (u\in E_0,\ v\in E).
\end{equation}

\begin{lem}[Individual leaves]\label{lem:leaves}
If $Y$ is a leaf and $I(Y)$ the pair of labels assigned to its two evaluations, then
\begin{equation}\label{eq:leaf}
 Y=E_0\cap\bigcap_{e\notin I(Y)}\rad Q_e .
\end{equation}
In particular $A$ maps $Y$ onto its corresponding target leaf.
\end{lem}
\begin{proof}
The inclusion from left to right follows directly from the support of the terms. For the other inclusion consider the radical of a single $Q_e$. Its nonzero blocks are pairings between distinct summands, with each summand occurring at most once. All of them are perfect. Therefore membership in its radical forces zero projection to every participating summand, with no possible cancellation. After the labels in $I(Y)$ are removed, each other leaf still participates. The center attached to $Y$ participates through another leaf, and every other center also has a leaf. At each node the two incident labels lie in different slots, whereas the two omitted labels lie in the same slot. So each node still participates. This leaves only $Y$. Equation~\eqref{eq:one} and invertibility transport the intersection.
\end{proof}

\subsection{Recovering projections before recovering subspaces}

For a center $X$ denote by $\pi_X$ the projection onto it in its slot. Fix an attached leaf $Y$. For $u\in Y$ and $v$ in the center slot, equation~\eqref{eq:one} reads
\[
 \delta_e\,\langle A|_Y\,u,\pi_{X'}Av\rangle
     =\langle u,\pi_Xv\rangle,\qquad e\in I(Y).
\]
It follows that there is an invertible center matrix $G_X$ with
\begin{equation}\label{eq:center}
 \pi_{X'}A=G_X\pi_X.
\end{equation}
For instance in the indicated bases $G_X=\delta_e^{-1}(A|_Y)^{-t}$. This matrix does not depend on the choice of leaf because $\pi_X$ is surjective.

Let $Y_{\rm all}$ be the direct sum of the leaves. By \eqref{eq:center}, $A$ preserves the common kernel $Y_{\rm all}\oplus C$ of all center projections. The leaf lemma makes the quotient by $Y_{\rm all}$ intrinsic under the comparison. Identifying it with $C$ gives an invertible map on the node quotient in every slot. We have not yet excluded a leaf part in the image of a node, or a leaf or node part in the image of a center. The following coefficient comparisons will do so.

\section[The full comparison]{Excluding the off-diagonal maps}\label{sec:off}

\subsection{Formal identities in the label variables}

All identities obtained by substitution into \eqref{eq:full} can be used as formal polynomial identities, including over $\FF_2$. Indeed each coefficient of the trilinear identity can be read by putting a basis vector in each of the three distinct slots. A change of variables within one slot preserves the multidegree. We may consequently perform formal coefficient comparisons and then extend to a rational function field in the entries of the three label vectors.

We compare terms containing two labels and one vector from $E$. Take this last vector to have a specified image $v=Au$, possible by invertibility. The relevant source coefficient vanishes. The target contributions as a polynomial in $z$ are
\begin{itemize}
\item the value of $T'_0$ with $v$ and the two appropriate components of $Fz$,
\item the bilinear expression $\sum_e\delta_e z_e Q'_e(v,Fz)$.
\end{itemize}
Here $v$ belongs to one slot at a time. The off-diagonal notation evaluates the second expression with no multiplicity factor.

First let $v$ range over a target leaf $Y'$. The center term vanishes. If $X'$ is its center, the second expression becomes
\[
 \left(\sum_{e\in I(Y)}\delta_e z_e\right)
       \langle v,\pi_{X'} Fz\rangle=0.
\]
The first factor is a nonzero linear form in independent indeterminates. It is nonzero even if the two coefficients add to zero in the field. Since a polynomial ring over a field has no zero divisors, the second factor vanishes for every $v$. Every center has a leaf, so every center component of $Fz$ is zero.

Next let $v$ range over target nodes. On their sum we must have
\begin{equation}\label{eq:nodeF}
 \left(\sum_e\delta_e z_e P'_e\right)(v,\pi_{C'}Fz)=0.
\end{equation}
The matrix of the form in parentheses is invertible over $K(z)$. To prove this, restrict to a single cycle. Its six labels are distinct, as is seen from the table since each of the three nonzero shifts is smaller than $k$. Set the three coefficients on edges $1\to2$, $3\to4$, $5\to6$ to one and the other three to zero. This specialization is possible because the $\delta_e$ are units. The resulting form is a direct sum of three perfect off-diagonal pairings, so the determinant for that cycle is a nonzero polynomial. The full determinant is the product of these nonzero polynomials. The specializations used on different cycles need not be compatible. Equation~\eqref{eq:nodeF} now gives $\pi_{C'}Fz=0$.

Only leaf components of $F$ are left. Set all $u_i$ to zero in the original comparison. Every pairing of two leaf arguments vanishes, and the center term vanishes as well. Consequently
\[
 \prod_{i=1}^3 \left(\sum_j\delta_{(i,j)}z_{(i,j)}\right)
   =\prod_{i=1}^3 \left(\sum_j z_{(i,j)}\right).
\]
The coefficient of every monomial with one label per slot is one. Varying just one index proves that $\delta_{(i,j)}=t_i$ is independent of $j$, with $t_1t_2t_3=1$.

Divide the full map in slot $i$ by $t_i$. The result is still a comparison, by trilinearity. In what follows the notation $A,F$ refers to the normalized maps, with $D_i=I$. This normalization did not change any of the subspace conclusions.

Finally take $v$ supported on a center $X'$ in slot $i$. The coefficient with two labels and one vector now gives
\begin{equation}\label{eq:Fleaf}
 \sum_{Y\text{ attached to }X}
     \left(\sum_{e\in I(Y)}z_e\right)
           \langle v,\pi_{Y'} Fz\rangle=0 .
\end{equation}
All leaf shifts here use label coordinates solely in slot $i+1$. All the sums multiplying them use slot $i+2$ and have disjoint support for different leaves. Taking a coefficient in slot $i+2$ isolates the desired leaf shift, which must be zero by perfection of the evaluation. Thus $F=0$. In particular we obtain the following identity for every label.
\begin{equation}\label{eq:exact}
 Q'_e(Au,Av)=Q_e(u,v)\qquad(u,v\in E).
\end{equation}

\subsection{Recovering the node maps}

On $Y_{\rm all}\oplus C$ the pairings $Q_e$ descend to $P_e$ on $C$ since no center component occurs. Hence the induced comparison $A_C$ of the node quotients respects every labeled pairing. We next identify all the individual projections on $C_i$.

For a label joining slots $i$ and $i'$ take the image in $C_i^*$ of its contraction map from $C_{i'}$. It is the sum of the dual spaces of the nodes in slot $i$ incident with that label. Intersect two such images for the labels incident with a particular node. To see why this singles out that node, record the incoming and outgoing labels in the fixed cyclic orientation. Their slots are determined by the node's slot, so the only issue is the pair of indices. The table gives
\begin{center}
\begin{tabular}{ccccc}
\toprule
Node& Slot& Incoming& Outgoing& Difference\\
\midrule
1&1&$j+3$&$j$&$-3$\\
4&1&$j$&$j+1$&$1$\\
2&2&$j$&$j$&$0$\\
5&2&$j+1$&$j+2$&$1$\\
3&3&$j$&$j$&$0$\\
6&3&$j+2$&$j+3$&$1$\\
\bottomrule
\end{tabular}
\end{center}
For each slot the two differences are distinct modulo $k\ge7$. Once a position is known, the incoming index determines $j$. Thus no second node in that slot contributes to the intersection. This recovers every node dual space, and therefore the induced matrix $A_C$ is block diagonal on the nodes.

Write $G_j$ for its action on the first node of cycle $j$. Each of the first five perfect pairings has matrix $I$, so the actions on the six nodes in order are
\begin{equation}\label{eq:cycleaction}
 G_j,\quad G_j^{-t},\quad G_j,\quad G_j^{-t},
       \quad G_j,\quad G_j^{-t}.
\end{equation}
The last edge requires $G_j^{-1}(I+J_{h_j})G_j=I+J_{h_j}$. The centralizer of $J_h$ in $\End(K^h)$ consists of the polynomials in $J_h$. Indeed a cyclic vector generates a basis under consecutive powers of $J_h$. A commuting endomorphism is determined by its value on that vector, and every value is obtained by a unique polynomial of degree below $h$. Thus the allowed group is $(K[s]/(s^{h_j}))^\times$. In particular each slot contains a matrix and its inverse transpose from this cycle. Their determinants cancel within that slot.

\subsection{Why the duplicate evaluations are necessary in the proof}

The quotient description still permits a triangular action. We show explicitly that its off-diagonal entries are zero. Use \eqref{eq:exact} and the projection property \eqref{eq:center}. Fix a center $X$ in slot $i$ and a leaf $Y$ attached to it. Put $x\in X$ and $v\in C_{i+1}$. For the two labels $e,e'$ of $Y$ we have
\begin{equation}\label{eq:cancel}
 \langle G_Xx,\pi_{Y'}Av\rangle
   + P'_e(\pi_{C'}Ax,A_Cv)=0
\end{equation}
and the same equation with $e'$ in place of $e$. The left sides before applying the comparison vanish because the input vectors are a center and a node. The evaluation terms after applying it are identical.

The difference of the two equations gives equality of the two node functionals on $A_Cv$, as $v$ varies. These functionals have disjoint supports on the node sum of slot $i+1$, by the disjointness in Lemma~\ref{lem:ranks}. Because $A_C$ is onto, both functionals vanish. It follows from \eqref{eq:cancel} and invertibility of $G_X$ that $\pi_{Y'}Av=0$ for all such $v$. This holds for every leaf. Node vectors already have zero center projections by \eqref{eq:center}, so $A$ takes the node sums onto the node sums.

For an arbitrary center vector $x$ and a node vector in either other slot, testing \eqref{eq:exact} now gives just the vanishing of the node pairing on their images. The second image ranges over the whole corresponding node sum. Every node participates in a perfect pairing with a node in another slot. Thus $Ax$ has zero node projections.

It remains to test two center vectors, one on $X$ and one on any center in slot $i+1$, with the label of $Y$. The node terms vanish. The evaluation in which $X$ is the center and $Y$ is the leaf is the only contribution. The leaf is always in the successor slot of its own center, so the evaluation cannot also have a reversed contribution on these arguments. Its value must be zero for all vectors on $X$, proving that the second image has zero $Y'$ component. Varying $X,Y$ kills every leaf projection of every center image. This proves that $A$ is block diagonal throughout.

\section[Consequences of the construction]{All comparisons and their extra factors}\label{sec:groups}

\subsection{Completion of the parametrization}

With individual centers preserved, \eqref{eq:exact} on each center edge identifies the two matrices as inverse transposes. Connectedness of the graph for a name implies that the action on every positive center of that name is one common matrix and on each negative center its inverse transpose. Leaf edges force the action on every leaf to be the inverse transpose of its center matrix. The restriction to $T_0$ reads off the named constraints one by one since each term has its own occurrence spaces. Lemma~\ref{lem:terms} identifies the resulting maps, including the fixed line, with the original system comparison.

Conversely use any system comparison on all of its occurrences, extend by the forced dual actions and assign arbitrary allowed $G_j$ to the cycles as in \eqref{eq:cycleaction}. With the labels fixed these maps preserve \eqref{eq:full} term by term. Multiplying the three entire slot maps by $t_1,t_2,t_3$ with product one gives all the comparisons found above. The label multipliers recover the $t_i$ uniquely, and the remaining maps can be read from the diagonal blocks after this normalization. This gives the bijection \eqref{eq:trk}.

For composition, the slot multipliers commute with every map and multiply in their own slots. The rule $g\mapsto g^{-t}$ is a group homomorphism. The matrices on corresponding centers and nodes therefore multiply in the same order as the original comparisons. This proves the asserted compatibility, including for a composite between three different systems of the same format.

The normalized determinant contribution of a name in slot $i$ is its determinant raised to the signed count of copies. The fixed scalar name is harmless for any count. The node determinants cancel by \eqref{eq:cycleaction}, and normalized labels have determinant one. Restoring the multiplier in slot $i$ multiplies its determinant by $t_i^N$. This proves \eqref{eq:eight}.

\subsection{Conciseness and singular contractions}

Suppose that a vector in one slot gives zero contraction. By the rank bound it has no label part. The contractions against individual labels in the other slots therefore see exactly the pairings $Q_e$. Each summand in the chosen slot occurs in at least one of these pairings. Testing with a vector supported on its partner isolates its projection, since the pairs of one label have disjoint supports. Perfection forces every projection to be zero. This proves conciseness.

Now contract by an arbitrary vector in slot $i$. Choose any center in slot $i+1$ and all of its leaves in slot $i+2$. Restricted to that leaf sum, the resulting linear map to the dual of slot $i+1$ has image contained in the dual of that single center. An individual leaf occurs only with its center and labels in slot $i$. There are at least two leaves and each has the center dimension, so this map has a nonzero kernel. The contraction is singular, even when the contracting vector has components on every summand. This argument applies over every field extension.

\subsection{Pair adjoints and decompositions}

Consider a cube automorphism which fixes slot $i$ pointwise. Its multiplier $t_i$ equals one by the label action. The normalized action on that slot is therefore the identity. Every name has a positive copy in the slot, and every cycle has a node carrying $G_j$ or $G_j^{-t}$ there. Hence the named comparison and every $G_j$ are identities. The only remaining maps are mutually reciprocal scalars on the other two slots.

Suppose now that a pair adjoint on slots one and two is given over any field extension $K$. Thus
\[
 B(Px,y,z)=B(x,Qy,z).
\]
Use an indeterminate $t$. Both $I+tP$ and $I+tQ$ are invertible over $K(t)$, by their constant terms. Substituting $(I+tQ)^{-1}y$ into the identity with the identity maps added gives a cube automorphism
\[
 (I+tP,(I+tQ)^{-1},I).
\]
By the preceding paragraph both first matrices before inversion must be identical scalars. Comparing entries gives $P=Q=cI$ in the sense of a common scalar on their respective spaces. This proof works over finite $K$ because the automorphism calculation applied independently over $K(t)$. The same argument works for the other two pairs.

A nontrivial direct sum decomposition after scalar extension would give projections onto one summand that could be moved from one argument to another without changing the tensor evaluation. Since the tensor is concise, each nonzero direct summand must use a nonzero part of each slot. The projections would thus be nonscalar pair adjoints. It follows that the output is absolutely indecomposable in the direct sum sense.

This proves all structural assertions of Theorem~\ref{thm:marker}. The size bounds follow from Lemma~\ref{lem:balance}, \eqref{eq:hj} and \eqref{eq:N}. Writing out all $N^3$ entries and all the standard evaluation coefficients costs polynomial time. The construction only selects positions and copies entries and constants. This finishes the proof.

\subsection{Order factors and marked comparisons}

Over $\FF_q$ the unit group of $\FF_q[s]/(s^h)$ has order $(q-1)q^{h-1}$, because the constant coefficient must be nonzero and all remaining coefficients are free. Thus the unrestricted number of cube comparisons is the number of system comparisons times
\begin{equation}\label{eq:factor}
 F(q)=(q-1)^{k+2}\,q^{\sum_j(h_j-1)}.
\end{equation}
This includes the case of an empty comparison set. If a single multiplicative character $\chi$ is used as the first weight with remaining two weights trivial, the same factor applies to comparisons with output product equal to a prescribed unit and system character equal to that unit. Indeed the slot multipliers have product one.

For three different weights, division by \eqref{eq:factor} without further analysis could give a wrong answer for the number with specified individual determinants. For fixed system comparison $g$ and output prescription $(u_i)$, the extra scalars must solve
\[
 t_i^N=u_i/\chi_i(g),\qquad t_1t_2t_3=1.
\]
The product of the three right sides must be one. Given that condition, the first two right sides must be $N$th powers. Conversely any roots for the first two determine a valid third by the reciprocal product. Thus for this $g$ the number of scalar choices is either zero or $\gcd(N,q-1)^2$. The cycle factors are independent in both cases. We will remove this dependence on $g$ for the trilinear input of Theorem~\ref{thm:all}.

\begin{cor}[Ordinary conjunction]\label{cor:pack}
Over any common field, a polynomial-length list of ordinary comparisons of bounded-order named systems reduces in polynomial time to one ordinary three-tensor comparison. This applies in particular to a list of ordinary cube comparisons.
\end{cor}
\begin{proof}
Give different systems disjoint sets of names and impose all their terms. The resulting set of comparisons is the product of their comparison sets. Apply Theorem~\ref{thm:marker} with zero weights and $m=1$. The auxiliary factor always contains the identity. An empty list can be replaced by any fixed positive comparison.
\end{proof}

\section[Retaining the profile]{A unimodular transformation of the three determinants}\label{sec:allfield}

In this section the input is a single trilinear form in three independent slots. The automorphisms
\begin{equation}\label{eq:scalars}
 (r_1 I_{n_1},r_2 I_{n_2},r_3 I_{n_3}),\qquad
 r_1r_2r_3=1,
\end{equation}
are present for every tensor. We will use them to absorb exactly the extra scalars introduced by the enlarged cube. This argument would fail on a general named system with unrelated constraints on its slots.

\subsection{An integral change of coordinates}

Put $w_i=l/n_i$ and $w=(w_1,w_2,w_3)$. This row is primitive. For each prime dividing $l$ some $n_i$ has the same valuation as $l$, so that prime cannot divide every $w_i$. The character $\prod_i v_i^{w_i}$ on determinant triples is trivial on the determinants of \eqref{eq:scalars}. In the lattice of integral characters trivial on the scalar torus it is a generator. Indeed such a character with weights $c_i$ has $n_1c_1=n_2c_2=n_3c_3$ by substitution of two independent formal units. Their common value is divisible by $l$.

\begin{lem}\label{lem:unimod}
One can construct $U$ satisfying \eqref{eq:primitive}, with both $U$ and $U^{-1}$ integral and of entrywise absolute value polynomial in $l$. If the three dimensions agree one may take $U=I$.
\end{lem}
\begin{proof}
For a pair of positive integers $a',b'$ with gcd $d'$, choose $u,v$ with $ua'+vb'=d'$ and $|u|,|v|\le 1+\max(a',b')$. Right multiplication by
\[
 \begin{pmatrix}u&-b'/d'\\ v&a'/d'\end{pmatrix}
\]
has determinant one and sends $(a',b')$ to $(d',0)$. Apply this operation on coordinates one and two of $w$, then on coordinates one and three. The result is a matrix $R$ with $wR=(1,0,0)$. Similarly take $R_0$ with $(1,1,1)R_0=(1,0,0)$. Then $U=R_0R^{-1}$ works. A constant number of products of matrices with entries $O(1+l)$, and their inverses of determinant one, have the indicated bounds. When $w=(1,1,1)$ take the same choices in both operations.
\end{proof}

\subsection{Absorbing the scalars without extracting roots}

Use the three input names with the rows of $U$ as weights in Theorem~\ref{thm:marker}. Use $m=l$. For a cube comparison with parameters $(g,t,(G_j))$ the triple in \eqref{eq:eight} is
\[
 t^N\cdot U(\det g_1,\det g_2,\det g_3),
\]
where powers and products of tuples are componentwise. Write $s=U^{-1}t$ multiplicatively. The equality $t_1t_2t_3=1$ gives
$\prod_i s_i^{l/n_i}=1$. Now put
\begin{equation}\label{eq:absorb}
 r_i=s_i^{N/n_i},\qquad \widehat g_i=r_i g_i.
\end{equation}
The exponents are integers since $l\mid N$. Multiplying the three scalars gives
\[
 \prod_i r_i=\left(\prod_i s_i^{l/n_i}\right)^{N/l}=1.
\]
Thus $\widehat g$ still compares $T$ to $T'$, and
\begin{equation}\label{eq:transformed}
 U(\det\widehat g_1,\det\widehat g_2,\det\widehat g_3)
      = t^N\cdot U(\det g_1,\det g_2,\det g_3).
\end{equation}
Every quantity used is defined by products and inverses in $K^\times$. This remains valid over imperfect fields and over finite fields whose unit groups have large common factors with the dimensions.

Conversely take any original comparison $\widehat g$ and any auxiliary factors of \eqref{eq:trk}. The values $r_i$ in \eqref{eq:absorb} depend on $t$ alone. Thus $g_i=r_i^{-1}\widehat g_i$ recovers a system comparison for the construction. This proves \eqref{eq:profiles} and shows that after the change of parameters the auxiliary factors are independent of the original comparison and of its determinant triple. Since $t\mapsto r$ is a homomorphism into central scalars, the change of parameters is compatible with composition.

For the automorphism group this gives a direct product with the auxiliary factors of \eqref{eq:trk}. It gives the same direct product on the determinant-one subgroups because $U$ is invertible over $\ZZ$ and therefore has trivial kernel on triples of units over every field. On a finite field it gives the factor \eqref{eq:factor} at every corresponding determinant tuple. In particular the conclusion applies even when a prescribed tuple is absent. No counting algorithm for the system group is involved.

\subsection{Size and linear growth on cubes}

The side is polynomial in $l$ and the input size, since the weights in Lemma~\ref{lem:unimod} have polynomial magnitude. Also $l\le n_1n_2n_3$. For a cube input of side $n$ we have $l=n$ and $U=I$. Use one positive and one negative center of each original name in each slot, and put the input term on its three positive centers in the appropriate slots. With two leaves per center the contribution in every slot of each name is zero in signed count. One additional leaf on a negative center in the preceding slot supplies a positive unit at exactly the desired slot for each name.

These choices give equal total dimension contributions of the original names in the three slots. The fixed line uses only constantly many centers and leaves to impose its multiplication, balance dimensions and choose the required parity. Hence $d_0=O(n)$, $k=O(1)$, $m=n$ and $h_j=O(n)$ by \eqref{eq:hj}. Equation~\eqref{eq:N} gives $N=O(n)$. This finishes the proof of Theorem~\ref{thm:all}.

\begin{cor}\label{cor:decision}
Over every field, both ordinary and special-linear comparison of trilinear forms reduce by the very same transformation to the respective comparison on concise, absolutely indecomposable cubes with scalar pair adjoints and singular contractions in all three slots. The conclusions hold for ordinary and special-linear comparison over all extension fields simultaneously.
\end{cor}
\begin{proof}
Ordinary comparison is nonemptiness of the profile and special-linear comparison is membership of $(1,1,1)$ in it. Both predicates are preserved by $U$.
\end{proof}

A general prescription $c=(c_i)$ with all $c_i\ne0$ can either be transferred to $Uc$ by the preceding construction or made into an identity prescription before any other reduction. In the latter procedure let $H_i$ be diagonal with first entry $c_i$ and the remaining entries one. Replace $T'$ by the target evaluated on $H_i$ in its respective slots. A comparison of determinant one to that target gives a comparison of determinant $c_i$ in slot $i$ to the old target by composing with $H_i$. The inverse composition proves the converse. This also handles one-dimensional slots.

\section[The scalar quotient]{The determinant quotient over a finite field}\label{sec:quotient}

From here on let the field be $\FF_q$, set $M=q-1$ and use $C_m=\ZZ/m\ZZ$ with additive notation. We use a generator of $\FF_q^\times$ only to reason about its abstract group structure. The actual reduction will use matrices of exponents on units.

\subsection{Cosets and the forced subgroup}

\begin{lem}\label{lem:coset}
A nonempty profile of comparisons $T\to T'$ is a translate of the image of $\Aut(T)$ under the three determinants. This subgroup contains the image of
\begin{equation}\label{eq:matrixB}
 B_*=\begin{pmatrix}
 n_1&0\\
 0&n_2\\
 -n_3&-n_3
 \end{pmatrix}
 \quad\text{on }C_M^2.
\end{equation}
\end{lem}
\begin{proof}
With one comparison $g$ fixed, another is precisely $gh$ for an automorphism $h$ of $T$. The determinant map is a homomorphism into an abelian group. Formula~\eqref{eq:matrixB} is obtained by substituting $r_1,r_2,(r_1r_2)^{-1}$ in \eqref{eq:scalars}.
\end{proof}

Consequently quotienting a nonempty profile by $\im B_*$ loses no information about membership of the identity. An element of the profile representing the identity coset can be corrected by an input scalar automorphism. The same assertion is true of the empty profile under the convention that its image is empty.

Apply $U$ to the determinant triples of the input. Call the resulting coordinates $x,y,z$ and put
\[
 Z=xyz=\prod_{i=1}^3(\det g_i)^{l/n_i}.
\]
For rectangular systems this defines $Z$ by the weighted product, consistent with \eqref{eq:product} for cubes. We replace the third coordinate by $Z$ while retaining $x,y$. This further change on triples of units is unimodular, with inverse $z=Z/(xy)$. Multiplicative and additive descriptions refer to the same integer matrices.

\begin{prop}\label{prop:smith}
In the coordinates $(x,y,Z)$ the two-column integer matrix representing \eqref{eq:matrixB} has zero last row. Its first two rows form a matrix $D$ with Smith factors $a,b$ of \eqref{eq:ab}. Hence the quotient of $(\FF_q^\times)^3$ by the forced subgroup is isomorphic to
\[
 C_M\times C_d\times C_A,\qquad
 d=\gcd(b,M),\quad A=\gcd(a,M).
\]
The first factor is the coordinate $Z$, and the last two describe the quotient of $(x,y)$ by $\im D$.
\end{prop}

\begin{proof}
By \eqref{eq:primitive} the last row after replacing $z$ by $Z$ gives
\[
 (l/n_1,l/n_2,l/n_3) B_*=(0,0).
\]
The map on rows was unimodular, so it preserves the ideals generated by the entries and by the two-row minors. The first ideal for $B_*$ is generated by $a$. The second is generated by $\gcd(n_1n_2,n_1n_3,n_2n_3)=ab$. After the change of rows these are the ideals of the entries and of the determinant of $D$. The elementary Smith identities~\cite{stanley} give the stated factors. In particular the square matrix $D$ has full rank over $\QQ$. Reducing its Smith factorization modulo $M$ is allowed since the two unimodular basis changes stay invertible. Multiplication by $u$ on $C_M$ has cokernel of order $\gcd(u,M)$ and this cokernel is cyclic. The last coordinate has zero scalar image, giving the remaining factor of order $M$.
\end{proof}

\subsection{The small part and the large part}

For a finite abelian group of exponent dividing $M$, use the term character for a homomorphism into $\FF_q^\times$, including the trivial homomorphism. Characters separate points. For example write the group as a product of cyclic groups of orders dividing $M$ and embed each factor into $\FF_q^\times$. The same argument applied to the quotient by a subgroup $H$ shows that any point outside $H$ can be separated from it by a character trivial on $H$. By taking a primary component of the quotient one can choose the character to have prime-power order.

A character on the full triple descends to the quotient exactly when it is trivial on the forced scalars. Its part on the first two coordinates $(x,y)$ has order dividing $d$, since $A\mid d$. We can enumerate the primary characters on this part as follows. For a prime $\ell$ dividing $d$ put
\begin{equation}\label{eq:primeparams}
 e=v_\ell(M),\qquad r=\ell^e,\qquad
 s=\ell^{v_\ell(d)}.
\end{equation}
Go through the pairs $0\le u,v<s$, retaining those with
\begin{equation}\label{eq:descent}
 (u,v)D=(0,0)\pmod{s}.
\end{equation}
The list of characters is exactly
\begin{equation}\label{eq:Y}
 Y=(x^u y^v)^{M/s}.
\end{equation}
Indeed a character killed by $s$ on the two copies of $C_M$ has each exponent a multiple of $M/s$ modulo $M$. Condition \eqref{eq:descent} means precisely that this character kills the forced scalar image. Distinct retained pairs remain distinct characters on the quotient because the natural projection onto it is surjective. The number retained is
\[
 \ell^{v_\ell(A)+v_\ell(d)}
\]
by Proposition~\ref{prop:smith}. No actual determinant values are computed during enumeration.

The character on $Z$ can have much larger order. Even for fixed characteristic $p$, the exponent $M$ can grow exponentially in the field degree. In the next section we normalize the characters on that component without searching the group of units.

\subsection{Examples of the quotient}

If $n_1,n_2,n_3$ are pairwise coprime, $a=b=1$. Only $Z$ remains. The exact criterion for that conclusion over $\FF_q$ is that no prime dividing $M$ divide two of the three dimensions. This follows from the description of the valuations of $b$ after \eqref{eq:ab}. For instance a prime may divide all three dimensions to high order in characteristic equal to that prime, with no contribution from it to the scalar quotient.

If $n_1=n_2=n_3=n$ and $n\mid M$, then $A=d=n$. The quotient is $C_M\times C_n^2$. The two extra factors can survive even if $Z$ has a representative equal to one. For example the abstract singleton in this quotient whose $Z$ coordinate is the identity but whose next coordinate is nonzero cannot contain the identity. The upper bound must handle such cosets without knowing a priori how large the actual stabilizer image is.

The arithmetic is unchanged on nonconcise input. In that case there may be additional freely adjustable determinant factors on radicals. Our reduction only uses the universal subgroup and hence remains valid in the presence of these extra automorphisms.

\section[Separation]{A polynomial list of character tests}\label{sec:separate}

\subsection{Normalizing the exponents}

Use $(x,y,Z)$ as in Section~\ref{sec:quotient}. Begin with the single test $Z=1$. For each prime $\ell\mid d$ and each retained character $Y$ in \eqref{eq:Y}, use the tests
\begin{equation}\label{eq:mixed}
 Z^\alpha Y=1,\qquad
 \alpha\in\{0\}\cup
 \{(M/r)\ell^j:0\le j<e\}.
\end{equation}
Each test asks for existence of one comparison satisfying the indicated equation. In particular there is no requirement that the algorithm receive the same witness on two different tests.

\begin{prop}[Separation]\label{prop:separation}
A comparison of the original tensors with all three determinants one exists if and only if every test on this list succeeds.
\end{prop}

\begin{proof}
A determinant-one comparison satisfies all the equations. For the converse assume that every test succeeds. The first test gives nonemptiness. In the quotient $Q$ of Proposition~\ref{prop:smith} the image of the profile is a coset $vH$. Suppose it does not contain the identity. In $Q/H$ the image of $v$ is nontrivial, so there is a character of prime-power order, say a power of $\ell$, trivial on $H$ and nontrivial on $v$. Call its pullback to the original profile coordinates $\psi$. Its value is a constant different from one throughout that profile.

If $\ell$ does not divide $d$, then $\psi$ is a power of $Z$, contradicting the first test. In fact the same contradiction holds for any $\psi$ with trivial part on $(x,y)$. Thus $\ell\mid d$. Its part on $(x,y)$ is one of the retained $Y$. Its part on $Z$ has the form $Z^{(M/r)t}$ for $t$ defined modulo $r$. If $t=0$ we already have a failed test. Otherwise write $t=\ell^j u_0\bmod r$ for $0\le j<e$ and $u_0$ prime to $\ell$. Raise the whole character to an exponent $v_0$ inverse to $u_0$ modulo $r$. The order of the character divides $r$, so powering by this unit preserves nontriviality on $v$. It also preserves triviality on $H$. The part on $(x,y)$ remains in our list and the resulting exponent on $Z$ is precisely one of the choices in \eqref{eq:mixed}. This is again a failed test.

Consequently the quotient coset contains the identity. The correction by a scalar automorphism in Lemma~\ref{lem:coset} lifts membership of the identity to the original profile.
\end{proof}

The proof uses the subgroup structure twice. Quotienting is justified because \emph{every} profile direction contains the scalar subgroup. Separation is justified because the set left after quotienting is one coset. Knowing only that each of several arbitrary subsets of a group contains some point in each of the tested kernels would not give such a conclusion for their union.

\subsection{Bit cost of the list}

The number of retained tests is at most \eqref{eq:cost}, including repetitions. Each $e$ is at most $\log_2 M$ when $M>1$. The largest $s$ is at most $d\le b\le n_1n_2n_3$. The preliminary loop over all $s^2$ pairs is therefore polynomial in dense input length. The prime list comes from $d$, which has polynomial \emph{value} in that length. Repeated division of $M$ by these primes and testing \eqref{eq:descent} use polynomially many bit operations. Even the large exponent $M/s$ needs only $O(\log q)$ bits. Thus all exponents, in original or changed coordinates, have polynomial bit length.

When $M=1$ there is just the initial test, which is vacuous apart from existence of an ordinary comparison. This agrees with the fact that $\GL$ and $\SL$ over $\FF_2$ are identical. When $d=1$ but $M>1$ there is also just the initial test, now potentially nontrivial.

\subsection{Why mixed characters occur}

It can be tempting to require $Z=1$ and then test the remaining two coordinates independently, each without retaining the condition on $Z$. The following example of a coset illustrates the loss of information.

\begin{ex}\label{ex:coset}
Use additive coordinates in $C_\ell^2$ and the set
\[
 \{(u,1-u):u\in C_\ell\}.
\]
It is a coset of the kernel of the sum. The projections individually contain zero, while the coset does not. The test of the sum detects this. The same phenomenon can couple different exponent scales. In $C_{\ell^e}\times C_\ell$ consider
\[
 \{(u,v):u+\ell^{e-1}v=\ell^{e-1}\pmod{\ell^e}\}.
\]
Both projections contain zero. The first coordinate ranges through a subgroup of order $\ell$. Reducing that coordinate modulo $\ell^{e-1}$ makes the coset indistinguishable from its direction subgroup when $e>1$. The equation that separates it uses a full-order character on the first coordinate.
\end{ex}

This last example explains why the occurrence of a small $\ell$-primary factor in $(x,y)$ does not by itself let us discard the large power of $\ell$ in $M$. The constructions below encode the required combinations while keeping the output polynomial in the input length.

\section[Product equations]{Putting one character on a prime-sided cube}\label{sec:prime}

\subsection{From integer weights to products}

Call an integer weight vector short if the sum of its absolute entries is polynomially bounded in the size of the original data. A character given by short weights on a named system can be tested on a single cube. Use the first row of weights in Theorem~\ref{thm:marker} for this character $\chi$ and use zero weights for the other two rows. For every output comparison the product of its three determinants is exactly
\begin{equation}\label{eq:trivialslot}
 t_1^N t_2^N t_3^N\chi(g)=\chi(g).
\end{equation}
Conversely every input comparison has lifts, and if $\chi(g)=1$, choosing $t_i=1$ gives a lift with all three determinants one. The count at a prescribed product has the factor \eqref{eq:factor}. These statements hold with no divisibility condition on the side.

The construction applies to the initial test in Section~\ref{sec:separate} since the row $(l/n_i)_i$ is short. It applies to any named system obtained after introducing scalar equations, even if those equations enforce very high powers on the scalar variables. Only the final weights in \eqref{eq:weights} need to be short.

\subsection{Free choice among sufficiently large odd sides}

\begin{lem}\label{lem:odd}
For a system and a short character as above there is an odd threshold $N_0$ polynomially bounded in the data such that any odd $N\ge N_0$ can be used for the product test. The cost is polynomial in the data and $N$. The structural and comparison assertions of Theorem~\ref{thm:marker} continue to hold, with the new size parameters.
\end{lem}
\begin{proof}
Take $m=1$, choose $d_0$ even and $k$ odd, and put $\eta=0$ initially. The side in \eqref{eq:N} is then odd and defines $N_0$. Write
\[
 (N-N_0)/2=uk+v,\qquad 0\le v<k .
\]
Increase every $h_j$ by $u$ and $h_1$ by a further $v$. This is precisely the permitted variant of Lemma~\ref{lem:ranks} and changes the side by $2uk+2v$. No other step depends on the common offset or on the parity of $d_0$. In particular the centralizer calculation still uses one Jordan block of the new size on each cycle.
\end{proof}

\begin{lem}[A prime avoiding the unit order]\label{lem:prime}
An odd prime $N>N_0$ not dividing $M$ can be found deterministically in time polynomial in $N_0+\log_2(M+1)$.
\end{lem}
\begin{proof}
For an integer $B\ge3$ the central binomial coefficient $\binom{2B}B$ is at least $2^B$, since each factor $(B+i)/i$ for $1\le i\le B$ is at least two. For a prime $r'$ the valuation of the coefficient is the sum over positive $j$ of
\[
 \left\lfloor\frac{2B}{(r')^j}\right\rfloor
    -2\left\lfloor\frac{B}{(r')^j}\right\rfloor.
\]
Each summand is zero or one. The entire prime power contributed by $r'$ is thus at most $2B$. With $\pi(x)$ the number of primes at most $x$, we have
\[
 2^B\le (2B)^{\pi(2B)}.
\]
This is the elementary central-binomial approach to prime density, as in estimates related to Bertrand's postulate~\cite{erdos}.

Set $u=N_0+\lceil\log_2(M+1)\rceil+5$ and $B=u^3$. For $u\ge5$ one has $1+3\log_2 u<u^2$, so $\pi(2B)>u$. At most $N_0$ primes are at most $N_0$ and at most $\log_2 M$ distinct primes divide $M$. Even after excluding two there is an eligible prime. Trial division on integers through $2B$ and a remainder test against $M$ suffice. The search bound is polynomial in the stated parameters.
\end{proof}

Combining the two lemmas gives an output in $\mathcal C$. If a polynomial list of such tests is desired, the same prime can be used for the entire list by taking the maximum of the thresholds first. Adjusting all sides in this manner does not couple the comparison parameters of the separate tests.

\subsection{The reverse implication on the promise class}

\begin{lem}\label{lem:reverse}
For every cube pair of common side $N$ coprime to $M$, $\Prod$ and $\Spc$ agree. For each product-one comparison the scalar correction is computable by integer arithmetic and field operations.
\end{lem}
\begin{proof}
If $M=1$ the assertion is immediate. Otherwise take an integer $b_0$ inverse to $N$ modulo $M$. Given the three determinants $d_i$ with product one, set $t_i=d_i^{-b_0}$. Their product is one and $t_i^Nd_i=1$. Thus the maps $t_i g_i$ still satisfy the original tensor equation and have determinant one. The converse follows by taking the product.
\end{proof}

The distinction between this lemma and \eqref{eq:trivialslot} is useful. The latter guarantees agreement of the two decisions on the image of a one-character construction even with a composite side. Lemma~\ref{lem:reverse} gives agreement on an entire promise class specified by side and field alone, so no recognition of the image of the construction is needed for the converse reduction.

\section[Frobenius]{Binary exponents in fixed characteristic}\label{sec:frob}

For fixed characteristic the representation of arbitrary exponents on matrix determinants has a direct solution. It is important to use successive Frobenius twists on spaces of the original dimension. A single symmetric power of degree comparable to $q$ would have very different size.

\begin{lem}[Frobenius on one named map]\label{lem:frob}
Let $p$ be prime and let $U$ be a named $n$-space over a field of characteristic $p$. In a named system one can introduce an $n$-space whose forced action on a comparison is
\[
 g^{[p]}=(g_{ij}^p)_{ij}
\]
where $g$ acts on $U$. All original comparisons extend uniquely. The auxiliary dimensions are at most $\binom{n+p-1}{p}$, and the number of additional maps is $O(p)$.
\end{lem}

\begin{proof}
Use the symmetric algebra of $U$ with the monomial basis coming from the given basis. For each $2\le j\le p$ take a space with the basis of $\Sym^j U$ and include the bilinear multiplication
\[
 U\times\Sym^{j-1}U\longrightarrow\Sym^jU.
\]
Images of pairs span, so the successive maps are forced to be those induced by $g$. These maps exist since the polynomial substitution action respects multiplication.

Introduce a fresh space $U_1$ with basis $f_i$ and the linear map $f_i\mapsto e_i^p$ into $\Sym^p U$. The image is stable under the induced maps because
\[
 \left(\sum_j g_{ji}e_j\right)^p
     =\sum_j g_{ji}^p e_j^p
\]
in the symmetric algebra. Thus the new map is forced as asserted. The inclusion from $U_1$ is linear by definition on the basis. We have not assumed that the rule $u\mapsto u^p$ on arbitrary vectors of $U$ is linear over the coefficient field. The use of a separate space also avoids any need to split a modular representation into invariant complements.
\end{proof}

\begin{prop}[Compilation of a character]\label{prop:binary}
For fixed $p$, over all explicit $\FF_{p^f}$ a single multiplicative equation
\[
 \prod_a (\det g_a)^{c_a}=1
\]
on a named system, with arbitrary signed binary weights $c_a$, reduces to a single product test in $\mathcal C$. The reduction takes deterministic polynomial time in the explicit input size and the bit lengths of the weights and field.
\end{prop}
\begin{proof}
Reduce every exponent modulo $M$ into $[0,M-1]$. For $M=1$ use exponent zero. Write the resulting integer as
\[
 \sum_{j=0}^{f-1} c_{a,j}p^j,\qquad 0\le c_{a,j}<p.
\]
For each name form the sequence of $f$ spaces beginning with the original and applying Lemma~\ref{lem:frob} to the last $n_a$-dimensional space each time. The action on the $j$th space is $g_a^{[p^j]}$, whose determinant is $(\det g_a)^{p^j}$ by applying Frobenius to the determinant polynomial. Use the weights $c_{a,j}$ on these spaces, with zero weight on all auxiliary spaces for their construction. The resulting short character agrees with the original character on field points.

For fixed $p$ the symmetric powers use dimensions polynomial in $n_a$ and there are $O(fp)$ maps per original name. Their dense arrays have polynomial length. The sum of the digit weights is at most $(p-1)f$ per name. Apply \eqref{eq:trivialslot} and Lemmas~\ref{lem:odd} and \ref{lem:prime}.
\end{proof}

This proposition uses $p$ as a fixed constant. Even if $p$ has a short binary description, the construction of $\Sym^p U$ can be prohibitively large. The dependence on $f$ is different, since $f\le \log_2 q$ and the maps are constructed at constant degree repeatedly. Also, reducing modulo $M$ makes this a statement about field points over the given finite field. The universal extension-field assertion of Theorem~\ref{thm:all} applies to the preceding algebraic construction and does not require an exponent reduction.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Generate the test list of Proposition~\ref{prop:separation} and express each test as a monomial on the original determinant triple via the integer matrix $U$ and \eqref{eq:primitive}. Proposition~\ref{prop:binary} turns each into a product test in $\mathcal C$. The list is polynomial by \eqref{eq:cost}. Its construction uses no decision answers.

Suppose there is a same-field many-one reduction on the promised product tests. Apply it to every member of the list. All resulting ordinary comparisons lie over the original common field, so Corollary~\ref{cor:pack} gives one ordinary comparison for their conjunction. Its construction is polynomial. Conversely a many-one reduction for $\Spc$ on general inputs applies directly to every promised product instance by Lemma~\ref{lem:reverse}. Finally the diagonal change of target following Corollary~\ref{cor:decision} gives arbitrary nonzero prescriptions.
\end{proof}

\section[Variable characteristic]{Two scalar equations for arbitrary finite fields}\label{sec:variable}

We now keep the weight magnitudes small without constructing a Frobenius twist in degree $p$. We first allow two output equations. The second equation controls the ambiguity introduced by a scalar line, up to the exact subgroup that is invisible in the desired input character.

\subsection{A mixed test}

Fix $\ell,e,r,s$ as in \eqref{eq:primeparams}, a pair $(u,v)$ as in \eqref{eq:descent}, and one of the exponents $\alpha$ from \eqref{eq:mixed}. Write $V=x^u y^v$. The condition on an input comparison is
\begin{equation}\label{eq:target}
 Z^\alpha V^{M/s}=1.
\end{equation}
The monomials $Z$ and $V$ are short on the three original spaces. Their exponents in \eqref{eq:target} may be large. Introduce two auxiliary lines with unknown multipliers $\lambda,\mu$ and impose the ordinary named condition
\begin{equation}\label{eq:linetest}
 \lambda^\alpha \mu^{M/s}=1
\end{equation}
by the multiplication construction of Section~\ref{sec:systems}. There is no requirement that $\lambda$ or $\mu$ already be the designated determinant monomials.

\begin{prop}\label{prop:two}
Equation \eqref{eq:target} reduces by one same-field construction to a $\Double$ instance satisfying conditions 2--4 of Section~\ref{sec:main}. On this instance $\Spc$ and $\Double$ agree.
\end{prop}
\begin{proof}
Apply Theorem~\ref{thm:marker} with $m=s$ and the three weights written multiplicatively as
\begin{equation}\label{eq:C}
 (\chi_1,\chi_2,\chi_3)=(C,\ Z\lambda^{-1}C^{-1},\ 1),
 \qquad C=V\mu^{-1}.
\end{equation}
All of these weights have polynomial absolute value, including those on the new lines. The potentially large integers in \eqref{eq:linetest} have only been used in binary powering on lines. The output side $N$ is a multiple of $s$.

On any comparison the product of the output determinants is $Z\lambda^{-1}$ and its first determinant is $t_1^NC$. If both are one, then $\lambda=Z$ and $C=t_1^{-N}$. In particular
\[
 C^{M/s}=t_1^{-M(N/s)}=1.
\]
It follows that $\mu^{M/s}=V^{M/s}$, so \eqref{eq:linetest} is exactly the desired equality on the original comparison. No choice of the unwanted power $t_1^N$ can change this conclusion.

Conversely if an original comparison satisfies \eqref{eq:target}, use $\lambda=Z$ and $\mu=V$. The system equation holds and all three entries in \eqref{eq:C} are one. The lift with $t_1=t_2=t_3=1$ has determinant one in every slot. This proves in order the implications from $\Double$ to the original condition, from the original condition to $\Spc$ on the output, and the automatic implication from $\Spc$ to $\Double$.
\end{proof}

The case $\alpha=0$ allows the first power to be omitted from \eqref{eq:linetest}. The proof still works. A test with trivial $Y$ can also be retained without altering the equivalence. In all these cases the extra lines have at most the cost of the general construction.

\subsection{One equation for moderate prime powers}

\begin{prop}\label{prop:smallprimary}
For any prime in the list of \eqref{eq:mixed} for which $r=\ell^e$ is polynomially bounded, each test at this prime reduces to one $\Prod$ test in $\mathcal C$, without a restriction on the characteristic.
\end{prop}
\begin{proof}
Write $\alpha=(M/r)\alpha'$ with $\alpha'=0$ or $\alpha'=\ell^j$ for $0\le j<e$. Equation~\eqref{eq:target} becomes
\[
 \big(Z^{\alpha'} V^{r/s}\big)^{M/r}=1 .
\]
The monomial inside parentheses has polynomial magnitude of its weights because $\alpha'\le r$ and $r/s\le r$. Introduce a line with multiplier $\lambda$ and impose $\lambda^{M/r}=1$ on the line. Use $Z^{\alpha'}V^{r/s}\lambda^{-1}$ as the product character in Section~\ref{sec:prime}. It has short weights. A successful product test forces $\lambda$ to equal the inner monomial. Conversely this value of $\lambda$ provides a successful lift from any solution of \eqref{eq:target}. The side adjustment of Lemmas~\ref{lem:odd} and \ref{lem:prime} is now available, since this argument imposes no divisibility on the side.
\end{proof}

For example, if $M$ is squarefree on the set of primes dividing $d$, each relevant $r$ is at most $d$. The other factors of $M$ need not be factored or bounded. More generally smallness of $r$ is sufficient even for primes repeated in both smaller Smith factors.

There is a useful refinement at a single exponent. Suppose $\alpha'\ne0$ and let $h=\gcd(\alpha',r/s)$. Divide the two inner exponents by $h$ and multiply the outer exponent by $h$. The same line construction now costs only the absolute weights of
\[
 Z^{\alpha'/h}V^{r/(sh)}.
\]
In particular when $j\ge e-v_\ell(s)$ the new exponent on $V$ is one and the exponent on $Z$ is at most $s$. The test with $\alpha'=0$ uses $V$ alone with outer exponent $M/s$. Thus even at a large $r$, only part of the original list can require the second determinant constraint by this method.

\section[Small slots]{Eliminating the second equation with exposed determinants}\label{sec:large}

A simple dimension trade-off broadens the variable-characteristic result. The key point is that a character descending through the forced scalars satisfies congruences on its exponents. When one relevant dimension is invertible modulo a prime power, these congruences determine one exponent from another. A line can then carry a short combination of the two large determinants, even if the original exponents were large.

\subsection{Exterior powers with a dimension bound}

Let $L_{\rm in}$ be the total bit length of the dense instance. Say that a determinant is available on a line if there is a polynomial-size enlargement of the system, computable deterministically, in which every original comparison extends and the multiplier on a designated based line is forced to be this determinant. We only need the elementary sufficient condition below.

\begin{lem}\label{lem:wedge}
A named map on a space of dimension $n\le C\log_2(2+L_{\rm in})$, for fixed $C$, has its determinant available on a line in every characteristic.
\end{lem}
\begin{proof}
For a named space $U$ introduce the exterior powers in increasing order by marking
\[
 U\times\bigwedge^{j-1}U\longrightarrow\bigwedge^j U,
 \qquad (u,v)\longmapsto u\wedge v,\qquad 2\le j\le n.
\]
In ordered wedge bases these bilinear maps have entries zero and signed ones. In characteristic two use the alternating exterior product, in particular $u\wedge u=0$. Each successive map on the target space of a wedge is forced by the spanning property of products, and the natural exterior action always supplies the required maps. At degree $n$ the space is a line with multiplier $\det g$. If $n=1$ the original space already serves as that line. The sum of the dimensions of the exterior powers is $2^n$, so all the dense multiplication tables together have polynomial size under the hypothesis.
\end{proof}

\begin{cor}\label{cor:twoexposed}
If two determinant coordinates are available on lines, then testing a prescribed triple reduces to one product test in $\mathcal C$ over arbitrary explicit finite fields.
\end{cor}
\begin{proof}
Mark the two line values directly at the desired constants. Use the third determinant, divided by its prescribed constant, as the short character in Section~\ref{sec:prime}. A constant divisor can be imposed on an additional marked line.
\end{proof}

\subsection{One exposed determinant and a coprime dimension}

Let $\psi$ be any $\ell$-primary character on the determinant triple, trivial on the forced scalar subgroup. Put $r=\ell^{v_\ell(M)}$. Write $D_i=\det g_i$ in this subsection. Since $\psi$ has order dividing $r$, there are integers $c_i$ modulo $r$ such that
\begin{equation}\label{eq:psi}
 \psi=(D_1^{c_1}D_2^{c_2}D_3^{c_3})^{M/r}.
\end{equation}
In particular for \eqref{eq:target} all the $c_i$ are obtained by multiplying the known rows for $Z$ and $V$ by $\alpha'$ and $r/s$ and adding, modulo $r$. Put the common character on the original slots before applying the following lemma.

\begin{lem}\label{lem:coprime}
Suppose the determinant at slot one is available on a line and $\gcd(n_2,\ell)=1$. Testing $\psi=1$ reduces to one product test in $\mathcal C$, with no size bound on $r$ and no characteristic restriction. The same holds after any permutation of the slots.
\end{lem}
\begin{proof}
Triviality on the scalar subgroup gives
\begin{equation}\label{eq:cong}
 n_1c_1=n_2c_2=n_3c_3\pmod r .
\end{equation}
Indeed the two coefficients after substitution of \eqref{eq:matrixB} must vanish after multiplication by $M/r$ modulo $M$. Take $u=c_3n_2^{-1}\pmod r$. The last equality in \eqref{eq:cong} yields
\[
 (c_2,c_3)=(u n_3,u n_2)\pmod r.
\]
Consequently, with $W=D_2^{n_3}D_3^{n_2}$, the character is exactly
\[
 \psi=\big(D_1^{c_1}W^u\big)^{M/r}.
\]
Introduce another line with multiplier $\lambda$. Using the given line for $D_1$, require $(D_1^{c_1}\lambda^u)^{M/r}=1$ by binary powering between lines. Test the short character $W\lambda^{-1}$ by a prime-sided product test. Success forces the equality $\lambda=W$. Conversely the value $\lambda=W$ is permitted by any comparison passing the character test in \eqref{eq:psi}. The only coefficients on the two unexposed matrix actions are $n_3,n_2$, of polynomial value.
\end{proof}

The arithmetic in Lemma~\ref{lem:coprime} occurs only modulo a single prime power. It does not require $n_2$ to be prime to $M$. The choice of which dimension to invert can therefore depend on the prime.

\begin{proof}[Proof of Theorem~\ref{thm:var}]
Construct the initial $Z$ test and all mixed tests as in Proposition~\ref{prop:separation}. The initial test is already short. Use Section~\ref{sec:prime} for it, viewing the output also as a $\Double$ test since all three decisions agree for that output. Use Proposition~\ref{prop:two} on the mixed tests. This proves the unrestricted statement. When $d=1$ there are no mixed tests. When the primary powers are small use Proposition~\ref{prop:smallprimary}. On the exceptional primes in the third case use Lemmas~\ref{lem:wedge} and \ref{lem:coprime} in place of that proposition. All these transformations are chosen using known field and format data. The assertion for two logarithmic dimensions follows from Corollary~\ref{cor:twoexposed}.
\end{proof}

\begin{cor}\label{cor:varprom}
For arbitrary explicit finite fields, a same-field polynomial-time many-one reduction from $\Spc$ to $\Ord$ exists if and only if one exists from $\Double$ to $\Ord$ on the family of outputs of the first assertion of Theorem~\ref{thm:var}.
\end{cor}
\begin{proof}
On that family $\Double$ and $\Spc$ agree. Conversely reduce the list of $\Double$ instances and pack the resulting ordinary instances using Corollary~\ref{cor:pack}.
\end{proof}

This is an image promise. The assertion that $\Double$ and $\Spc$ agree on those pairs uses the specific line construction of Proposition~\ref{prop:two}. No assertion is needed about arbitrary composite-sided cubes with the same contraction and adjoint properties.

\section[Optimal tests]{Optimal homogeneous tests on the scalar quotient}\label{sec:optimal}

In this section we determine a test count, independently of how a character is compiled into a tensor. The model allows a query about any one character of $Q$. The input is a set $D$ promised to be empty or a coset of a subgroup of $Q$. The only question asked of $D$ by a character $\chi$ is
\begin{equation}\label{eq:probe}
 D\cap\ker\chi\ne\varnothing .
\end{equation}
The task is to decide whether the identity belongs to $D$. This model describes the separating part of Theorem~\ref{thm:main}. It allows choices depending on earlier answers. It excludes information about the presentation of the coset by arrays or by subgroups given with generators.

\subsection{A covering theorem}

We give the proof for any finite abelian $Q$ of exponent dividing $M$. Write $Q^*=\Hom(Q,\FF_q^\times)$, which is abstractly isomorphic to $Q$ by decomposing into cyclic factors. For a homomorphism $\chi$ write $\langle\chi\rangle$ for the cyclic subgroup of powers of $\chi$, and $\chi_\ell$ for its $\ell$-primary component. In this section use additive notation on $Q$ and multiplicative notation on characters.

\begin{lem}\label{lem:factorchar}
For $\eta,\chi\in Q^*$, one has $\ker\chi\subseteq\ker\eta$ if and only if $\eta\in\langle\chi\rangle$.
\end{lem}
\begin{proof}
One implication follows by taking powers. For the other, $\eta$ factors through $\im\chi$ by the kernel inclusion. This image is cyclic of some order $s\mid M$. In $\FF_q^\times$ the subgroup of order $s$ is unique. Hence the character on $\im\chi$ has image in that subgroup and acts by a power, proving the assertion.
\end{proof}

\begin{prop}\label{prop:cover}
A family of tests \eqref{eq:probe} suffices by conjunction if for every prime $\ell$ dividing $M$, the subgroups $\langle\chi_\ell\rangle$ from the tests cover $Q_\ell^*$. At least one test is required. Conversely, any correct deterministic strategy has this covering property along its transcript on $D=Q$.
\end{prop}

\begin{proof}
For sufficiency, the empty set fails the first test. If $D=x+H$ is a nonempty negative coset, there is a primary character $\eta$ trivial on $H$ and nontrivial on $x$. By the covering hypothesis $\eta$ is a power of some $\chi_\ell$ on the list. The primary projection $\chi_\ell$ itself is a power of $\chi$, by the Chinese remainder theorem for the order of $\chi$. Thus $\ker\chi\subseteq\ker\eta$, so the selected test fails. Every positive input passes every test.

For necessity all answers to \eqref{eq:probe} on $Q$ are affirmative. Fix the resulting list, no matter how it was chosen. Suppose a nontrivial $\ell$-primary character $\eta$ is missing from the indicated cover. Choose $x\in Q$ with $\eta(x)$ of order $\ell$. Such an element exists since $\im\eta$ is a nontrivial cyclic $\ell$-group. Put
\[
 D_\eta=x+\ker\eta .
\]
This is a negative coset. For each queried $\chi$ we have $\eta\notin\langle\chi\rangle$, since any primary element of that cyclic group would belong to $\langle\chi_\ell\rangle$. By Lemma~\ref{lem:factorchar}, $\eta$ does not vanish identically on $\ker\chi$. Its image there is a nontrivial subgroup of $\im\eta$, so contains the unique subgroup of order $\ell$. Thus there is $y\in\ker\chi$ with $\eta(y)=\eta(x)$. This $y$ belongs to $D_\eta$. The negative input therefore passes all the tests on the affirmative transcript. Induction on the steps of the strategy gives the same transcript and the same output, a contradiction. With zero tests even the empty input could not be distinguished from $Q$.
\end{proof}

A cover of a finite abelian $\ell$-group by cyclic subgroups must include every maximal cyclic subgroup. Indeed any generator of the latter must be covered by a cyclic subgroup containing that whole subgroup. All maximal cyclic subgroups together suffice by finiteness. For different primes the lists may be superimposed by padding shorter lists with trivial characters and multiplying the chosen primary characters at each index. Each primary component is recovered by powering. Therefore Proposition~\ref{prop:cover} proves that the exact number is $c(Q)$ in \eqref{eq:cover}, including for the trivial group.

\subsection{Counting the maximal cyclic subgroups}

Here is an explicit count specialized to the scalar quotient. If $\ell$ divides $M$ write
\[
 e=v_\ell(M),\qquad \beta=v_\ell(d),\qquad
 \gamma=v_\ell(A).
\]
Then $e\ge\beta\ge\gamma\ge0$. For $j\ge0$ and $u\ge0$ put $m_j(u)=\min(j,u)$, and set
\begin{align*}
 H_j&=\ell^{m_j(e)+m_j(\beta)+m_j(\gamma)},\\
 H'_j&=\ell^{m_j(e-1)+m_j((\beta-1)_+)+m_j((\gamma-1)_+)},
\end{align*}
where $t_+=\max(t,0)$.
\begin{prop}\label{prop:number}
The number of maximal cyclic subgroups in this primary component is
\begin{equation}\label{eq:formula}
 c_\ell=\sum_{j=1}^{e}
 \frac{H_j-H'_j-H_{j-1}+H'_{j-1}}{\ell^j-\ell^{j-1}}.
\end{equation}
\end{prop}
\begin{proof}
Let $P=Q_\ell^*$. A nonzero $v\in P$ generates a maximal cyclic subgroup precisely when $v\notin\ell P$. If $v=\ell w\ne0$ then $w$ has larger order and its group contains $v$. Conversely in a strictly larger cyclic $\ell$-group any member of a proper subgroup is divisible by $\ell$ in the larger group.

In a cyclic factor of order $\ell^u$, the number of elements killed by $\ell^j$ is $\ell^{m_j(u)}$. It follows that $H_j$ and $H'_j$ count the elements killed by $\ell^j$ in $P$ and $\ell P$, respectively. Their difference counts those of order at most $\ell^j$ outside $\ell P$. Subtract the previous difference and divide by the number $\ell^j-\ell^{j-1}$ of generators per cyclic group of order $\ell^j$. The result counts exactly the maximal cyclic subgroups of that order.
\end{proof}

Counting all cyclic subgroups by grouping elements of each order is standard~\cite{toth,tarn}. The subtraction for $\ell P$ is essential here because short cyclic subgroups might already be covered by longer ones. It also avoids an incorrect simplification in which one takes only the cyclic subgroups of largest order. In $C_{\ell^e}\times C_\ell$ with $e>1$, the second standard basis vector generates a maximal cyclic subgroup of order $\ell$.

\begin{ex}[Equal valuations]
If $\beta=\gamma=e$, then $\ell P$ contains every element of order below $\ell^e$. Hence
\[
 c_\ell=\frac{\ell^{3e}-\ell^{3(e-1)}}{\ell^e-\ell^{e-1}}
        =\ell^{2(e-1)}(\ell^2+\ell+1).
\]
For cubes over $\FF_3$ of even side there are seven tests in this model. For odd side there is just the one product test. For cubes over $\FF_4$ of side divisible by three the corresponding count is thirteen.
\end{ex}

\begin{ex}[One small extra factor]
If $\beta=1,\gamma=0$, then
\[
 c_\ell=(e-1)(\ell-1)+(\ell+1).
\]
For $e=1$ this is the projective line count. For $e>1$, the contribution of $j=1$ in \eqref{eq:formula} is $\ell$, each $1<j<e$ contributes $\ell-1$ and $j=e$ contributes $\ell$. In particular the count can grow linearly in $e$ with both smaller Smith factors fixed.
\end{ex}

\subsection{Constructing an optimal list without factoring \(M\)}

It remains to show that an optimal list can be generated within the polynomial bound. We describe explicit steps, since a generic enumeration of $Q^*$ might have length comparable to the field order.

For each $\ell\mid d$, the normalized list \eqref{eq:mixed} contains at least one generator of every maximal cyclic subgroup of $Q_\ell^*$. To see this, start with any generator and normalize its $Z$ coefficient by the same power as in Proposition~\ref{prop:separation}. This operation is an automorphism of its cyclic subgroup and leaves an allowed part on $(x,y)$. Zero $Z$ coefficient needs no normalization. The list also includes the pure $Z$ choices by taking $Y$ trivial.

Remove redundancies and discard proper cyclic subgroups. The comparisons for this step can use ordinary integer congruences. In coordinates $(x,y,Z)$ the exponents of a primary character are multiples of $M/r$ modulo $M$. Divide by $M/r$ to obtain a triple $(b_1,b_2,b_3)$ modulo $r$. For another triple $(b'_1,b'_2,b'_3)$ its membership in the cyclic group of the first is precisely solubility of
\[
 u b_i=b'_i\pmod r,\qquad i=1,2,3 .
\]
This criterion holds since we are using pullbacks from a surjective quotient map. Each congruence is either inconsistent or specifies a single residue modulo $r/\gcd(b_i,r)$. These moduli are powers of $\ell$, so a solution of the strongest condition need only be checked against the others. Test both inclusions for equality and keep a single representative in each equal class. With the full list before pruning bounded by \eqref{eq:cost}, pairwise comparisons have polynomial cost.

The remaining primes of $M$ form a cyclic part of the quotient. Compute
\[
 M_0=M\Big/\prod_{\ell\mid d}\ell^{v_\ell(M)} .
\]
For all primes dividing $M_0$ the primary component is solely from $Z$. The one character $Z^{M/M_0}$ generates the dual on this part, with trivial components at the already treated primes. No factorization of $M_0$ is needed, including in deciding the number of tests since every such $c_\ell=1$.

Pad and superimpose the lists as after Proposition~\ref{prop:cover}, including the $M_0$ character in the first position. Reduce the integer exponents of each resulting character modulo $M$. The list has length $c(Q)$ and polynomial bit complexity. Proposition~\ref{prop:binary} implements each character by one product test in fixed characteristic. Together with the converse of Proposition~\ref{prop:cover}, this proves Theorem~\ref{thm:probes}.

\subsection{A randomized variant}

The preceding argument also determines a bounded-question trade-off. Suppose a randomized algorithm may ask at most $t\ge1$ tests on every run in the abstract model. Its performance is the infimum over all inputs of its probability of a correct decision.

\begin{prop}\label{prop:random}
Set $s=\min(1,t/c(Q))$. The optimum performance with no false negatives is $s$. With two-sided error it is $1/(2-s)$.
\end{prop}
\begin{proof}
The case $t\ge c(Q)$ follows from the deterministic strategy. Otherwise choose a uniform $t$-subset of the positions in the optimal combined list. Each primary character belongs to a cyclic subgroup tested at some position, hence is covered with probability at least $s$. By the separation argument the conjunction rejects every nonempty negative input with probability at least $s$. It always rejects the empty input, and always accepts a positive input. For two-sided error, after a passing conjunction accept with probability $1/(2-s)$, rejecting otherwise. The probability of erroneous acceptance on a negative input is at most $(1-s)/(2-s)$.

For the reverse choose a primary component with exactly $c(Q)$ maximal cyclic subgroups, and a generator from each. Condition on random choices for which the algorithm accepts $Q$. If the probability $a$ of this event is zero the upper bound is automatic. On every such choice the tested cyclic subgroups on that primary component contain at most $t$ of the selected generators. Hence some generator $\eta$ is covered with conditional probability at most $s$. On each remaining accepting choice the negative coset $D_\eta$ of Proposition~\ref{prop:cover} gives exactly the affirmative transcript. Its probability of erroneous acceptance is at least $a(1-s)$. With no false negatives $a=1$, giving the first upper bound. Otherwise performance is at most $\min(a,1-a(1-s))$, whose maximum on $[0,1]$ is $1/(2-s)$.
\end{proof}

The randomized statement concerns unrestricted distributions on query strategies. It does not require an implementation of exact rational sampling by a fixed finite number of fair bits. The deterministic reduction of Theorem~\ref{thm:main} uses none of this randomization.

\section[Variable order]{One dense tensor with any number of slots}\label{sec:anyorder}

The restriction to three input slots is unnecessary for the conjunction reductions. This extension depends on the distinction between the number of slots and the number of independently specified tensors. It uses the fact that the product of the dimensions of one dense array is already charged in its input length.

Let $m\ge 2$ now denote a possibly variable order, with independent slot dimensions $n_1,\ldots,n_m\ge1$. In this section write
\[
 D_{\rm arr}=\prod_{i=1}^m n_i,\qquad
 L=\lcm(n_1,\ldots,n_m),\qquad
 Z_m=\prod_i D_i^{L/n_i},\quad D_i=\det g_i.
\]
The format is explicitly listed even when some dimensions are one. In particular $m$ is bounded by the input length. The scalar subgroup on the slot maps comprises the tuples $(t_i I_{n_i})_i$ with $\prod_i t_i=1$. Let $\mathcal P$ be the primes dividing $M$ which divide at least two of the dimensions. For each $\ell\in\mathcal P$ put $r_\ell=\ell^{v_\ell(M)}$ and take an index $j_\ell$ maximizing $v_\ell(n_i)$, resolving ties by the given order.

\begin{thm}[Arbitrary dense order]\label{thm:any}
For the comparison of two explicitly given dense tensors of the same order $m$ with independent changes of determinant one, the following hold.
\begin{enumerate}
\item In fixed characteristic a nonadaptive conjunction of product tests on three-cubes in $\mathcal C$ suffices.
\item Over arbitrary explicit finite fields a nonadaptive conjunction of $\Double$ tests on three-cubes satisfying conditions 2--4 suffices. Each such test agrees with $\Spc$ on its constructed input. Product tests in $\mathcal C$ suffice if all $r_\ell$ for $\ell\in\mathcal P$ are polynomially bounded in the input length.
\end{enumerate}
In either case the number of tests is at most
\begin{equation}\label{eq:mprobes}
 1+\sum_{\ell\in\mathcal P}
 (1+v_\ell(M))\prod_{i\ne j_\ell}\gcd(n_i,r_\ell).
\end{equation}
All the constructions are deterministic, take polynomial time in the dense input length and use the same field.
\end{thm}

\begin{proof}
First, a single tensor of order $m$ can be represented by a named system of terms of order at most three with a polynomial bound uniform in $m$. For instance build a chain of products of the first $i$ spaces, starting with $i=2$ and ending with $i=m-2$ if $m\ge4$. Mark each product by its bilinear arrow and use the final product as one slot of the trilinear form. Each product space has dimension at most $D_{\rm arr}$ and there are at most $m$ arrows. Each dense table has at most $D_{\rm arr}^3$ entries. For $m=2$ use the fixed scalar line as before. Every comparison on the original slots has a unique extension on the added spaces, which receive zero weights. Thus it remains to separate the determinant cosets on the $m$ original slots.

For a prime $\ell\mid M$ abbreviate $e=v_\ell(M)$, $r=\ell^e$, and choose $j$ maximizing $v_\ell(n_j)$, also for primes outside $\mathcal P$. An $\ell$-primary character has the form
\[
 \left(\prod_{i=1}^m D_i^{c_i}\right)^{M/r},
 \qquad c_i\in C_r .
\]
It annihilates the forced scalar image if and only if all $n_i c_i$ are equal in $C_r$, by varying one slot scalar against the inverse scalar on another. Put $w_i=L/n_i$. Then $w_j$ is a unit modulo $r$, since the maximum valuation was used before truncation at $e$. We have the unique decomposition
\begin{equation}\label{eq:decomp}
 c_i=v w_i+b_i,\qquad
 v=c_j w_j^{-1}\pmod r,\qquad b_j=0,\qquad n_i b_i=0\pmod r.
\end{equation}
Indeed $n_iw_i=L=n_jw_j$, so subtracting the indicated multiple of $w$ makes all $n_i b_i$ equal to the value zero at $j$. The converse follows from the same equality. This argument also proves that the primary part of the character group of the scalar quotient has cyclic factors of orders
\[
 r,\qquad \gcd(n_i,r)\quad(i\ne j).
\]
Orders one may be omitted. In particular outside $\mathcal P$ every primary character annihilating the scalar image is a power of $Z_m$.

Start with the test $Z_m=1$. For $\ell\in\mathcal P$ put $s_i=\gcd(n_i,r)$ and $s=\max_{i\ne j}s_i$. All $s_i$ with $i\ne j$ divide $s$. The possibilities for $b_i$ there are $(r/s_i)u_i$ with $0\le u_i<s_i$. Write
\[
 V=\prod_{i\ne j}D_i^{(s/s_i)u_i}.
\]
The part of the character coming from $b$ in \eqref{eq:decomp} is $V^{M/s}$. The weights of $V$ are all below $s$ and those of $Z_m$ are at most $D_{\rm arr}$. There are at most $D_{\rm arr}$ tuples $(u_i)_{i\ne j}$ because $s_i\le n_i$.

Exactly as in Proposition~\ref{prop:separation}, normalize $v$ by powering the entire character by a unit modulo $r$. It suffices to test
\[
 Z_m^{(M/r)v}\,V^{M/s}=1,\qquad
 v\in\{0\}\cup\{\ell^a:0\le a<e\},
\]
for all the residual tuples. A separating primary character outside $\mathcal P$ would already be detected by the test $Z_m=1$. This proves sufficiency and the count \eqref{eq:mprobes}. The set $\mathcal P$ is determined by trial division on the dimensions followed by division tests on $M$, with no need to factor $M$.

Apply Proposition~\ref{prop:binary} to the short list of binary descriptions in fixed characteristic. In arbitrary characteristic use the proof of Proposition~\ref{prop:two} with $Z_m$ for $Z$ and the new $V$. That proof used only short weights for the two inner characters and their availability on the named system. When $r$ is small the proof of Proposition~\ref{prop:smallprimary} applies in exactly the same way. The initial product $Z_m$ always has short weights. All estimates are polynomial in $D_{\rm arr}$, $m$ and $\log q$ under the stated assumptions.
\end{proof}

\begin{cor}\label{cor:all}
Over finite fields of any one fixed characteristic, the following three same-field polynomial-time many-one reduction assertions are equivalent.
\begin{enumerate}
\item Product comparison on $\mathcal C$ reduces to ordinary three-tensor comparison.
\item Special-linear three-tensor comparison reduces to ordinary three-tensor comparison.
\item Special-linear comparison of a dense tensor pair of input-dependent order, with independent slots, reduces to ordinary three-tensor comparison.
\end{enumerate}
\end{cor}
\begin{proof}
For the first to the third, apply Theorem~\ref{thm:any} and reduce each product test, then pack the resulting ordinary comparisons by Corollary~\ref{cor:pack}. The third includes the second. The second implies the first by Lemma~\ref{lem:reverse}.
\end{proof}

\subsection{Interpreting the dependence on the order}

One useful feature of \eqref{eq:decomp} is that the maximizing index can depend on the prime. No single slot need have dimension divisible by all the others. Consider dimensions $6,10,15,7$ in a field where $2,3,5$ divide $M$. Then $L=210$, and the primitive row has entries $35,21,14,30$. At two one may take the first slot, at three the third slot, and at five the second slot. In each case an exponent in the primitive row is invertible at the prime in question. A normalization based on one coordinate globally would need to account for the fact that no entry of the row is a unit at all these primes.

If the $m$ dimensions all equal $n$ and $n\mid M$, the residual factor in \eqref{eq:mprobes} at a prime dividing $n$ is $\ell^{(m-1)v_\ell(n)}$. This can be exponential in $m$ at fixed $n$. The bound is still polynomial in the dense array length $n^m$. In contrast, for a polynomial list of unrelated forms on disjoint sets of slots, taking the product of all dimensions is not justified by the sum of the array lengths. The bounded-order system construction can represent that list, but the cost estimate for the separation step of Theorem~\ref{thm:any} cannot be transferred by the same argument.

\section[Realization]{Realizing profiles and interpreting the test bound}\label{sec:realize}

The distinction between an abstract coset and the profile of an actual comparison warrants a closer look. There are dimensions in which the full range of abstract cosets occurs, even with the structural constraints proved above. The following construction illustrates this fact. Its cost is polynomial in $q$ by value. It is independent of the bit-polynomial reduction in Theorem~\ref{thm:main}.

\begin{prop}[Realizing the full triple group]\label{prop:real}
Fix a finite field $\FF_q$ and write $M=q-1$. There is a single side $N$ divisible by $M$, bounded by a polynomial in $q$, with the following property. Every subgroup $H$ of $(\FF_q^\times)^3$ occurs as $\Det_{\FF_q}(B,B)$ for a concise cube $B$ of side $N$ with scalar pair adjoints and all contractions singular over every extension. Every translate of $H$ occurs as the profile from $B$ to an ordinary translate of $B$. The empty profile also occurs between cubes of this side satisfying the same structural conditions.
\end{prop}

\begin{proof}
Use $M^3$ independent named lines. List the elements of $H$ as triples of powers of a fixed generator of $\FF_q^\times$, padding the list with identity elements to length $M^3$. Write their exponent columns as an integer matrix $(w_{ia})$, with representatives in $[0,M-1]$. A system with no conditions on these lines has all their multipliers as independent variables. The homomorphism defined by these three rows has image exactly $H$, since each listed column gives the corresponding element by setting one line multiplier to the generator and all others to one. Every image is a product of powers of the listed elements.

Use the three rows as weights in Theorem~\ref{thm:marker}, with $m=M$. Then $t_i^N=1$ for every base-field unit, so the profile of the resulting cube against itself is $H$. For a prescribed triple $u$ of nonzero scalars choose a slot change $f$ with these determinants and take the target $B'=B\circ f^{-1}$ in slot notation. All comparisons are $f$ followed on its right by a source automorphism, so the profile is $uH$. Invertible changes preserve the structural conditions.

To realize the empty profile, include in every system above one additional term on three occurrences of the fixed line with coefficient zero. In the negative pair change just that coefficient on the target to one. The system now has no comparison and the marker theorem preserves this fact.

It remains to choose one common format. Start all systems with identical lists of centers. For each adjustable signed count, the initial correction of the number of leaves has size bounded by its fixed starting count plus $M$. Choose a common odd $d_0$ at least the maximum total center and leaf dimension needed in any slot under these bounds. Increase to this dimension with leaves of the fixed line. Choose a common odd $k\ge7$ at least the upper bound on all the label counts and add zero pairings up to that size. The formulas for the $h_j$ and $N$ are now independent of $H$. All choices have polynomial size in $q$.
\end{proof}

The prescription of $M\mid N$ here has a different purpose from choosing prime side in Lemma~\ref{lem:prime}. It suppresses the scalar ambiguity over the ground field. It cannot generally suppress that ambiguity over every extension in this construction for arbitrary named systems. In Theorem~\ref{thm:all} the ability to modify the input maps themselves by \eqref{eq:absorb} was what gave the extension-field conclusion.

\begin{cor}\label{cor:real}
In some common cube format over every fixed finite field, all the cosets relevant to the three-factor case $Q=C_M^3$ of Theorem~\ref{thm:probes} are realized by actual pairs satisfying conditions 2--4. In the model of homogeneous tests alone the exact worst-case count in this format is
\[
 \max\left(\{1\}\cup
 \{\ell^{2(e-1)}(\ell^2+\ell+1):\ell^e\parallel M\}\right).
\]
\end{cor}
\begin{proof}
The forced scalar subgroup for $M\mid N$ is trivial on determinants. Apply Proposition~\ref{prop:real} and the equal-valuation case of Proposition~\ref{prop:number}.
\end{proof}

The known method of producing a hard coset for a test strategy need not produce tensors that are difficult to distinguish by another method. For instance the auxiliary constraints in the proof of Proposition~\ref{prop:real} were chosen explicitly. An algorithm given the list of weights directly could read off its image by finite abelian group operations. The conclusion concerns the specified information model even when its inputs are realizable.

\section[Consequences]{Consequences and the remaining reduction}\label{sec:end}

\subsection{What an additional comparison algorithm would imply}

Suppose a procedure takes a pair of ordinary cubes in the class $\mathcal C$ and constructs a single ordinary three-tensor comparison over the same field, positive precisely when \eqref{eq:product} has a solution. If the procedure has polynomial cost in fixed characteristic, Theorem~\ref{thm:main} and Corollary~\ref{cor:all} give same-field many-one reductions from all the dense special-linear problems described there. No consistency checks among output witnesses would be needed. Their separate existence suffices because the original determinant set is a coset. If instead the procedure only decides \eqref{eq:product} in polynomial time, the conclusions become polynomial-time decision algorithms for those special-linear problems by evaluating the conjunction.

The distinction between a product-one witness and an arbitrary ordinary witness already occurs within the promise. To see it, take the system of the fixed scalar line alone and assign zero determinant weights. Choose the odd prime side of Section~\ref{sec:prime}. Every output automorphism has product equal to one by \eqref{eq:trivialslot}. Over any finite field with more than two elements choose $u\ne1$ in its multiplicative group. Make an ordinary target change with determinants $(u,1,1)$ as in Proposition~\ref{prop:real}. Every comparison to the resulting target has product $u$ and hence fails the product test. Both cubes retain all four conditions. The ordinary comparison of this pair and that of the unmodified self pair are both positive. This only distinguishes the two predicates on the very same inputs. It places no restriction on possible transformations of those inputs.

\subsection{Field and representation costs}

For clarity, the three uses of integer size in the proof can be separated. First, the signed copy counts in the marker construction cost their magnitude. The lcm of the slot dimensions fits this budget even for variable dense order. Second, a multiplication between lines realizes a binary exponent at logarithmic cost once the multiplier is actually available on a line. This is what makes the auxiliary condition in Proposition~\ref{prop:two} affordable. Third, powers of a matrix determinant can be represented by repeated twists at a cost polynomial in the extension degree when the characteristic is fixed. A bound polynomial in the number of bits of an exponent does not follow from the signed copy construction alone.

As an illustration, taking $m=M$ in Theorem~\ref{thm:marker} is acceptable for a fixed field and gives the full realization result above. Using it for every growing field would charge $q-1$ by value. By contrast Proposition~\ref{prop:two} requires divisibility only by $s\le d$. The price of keeping that divisor small is the additional output equation. The prime-sided result in fixed characteristic avoids either divisibility requirement on the final tests.

\subsection{The open question}

The remaining question in fixed characteristic concerns one specified product on a highly restricted class of cubes. Even on the images of our constructions the variable part of that product can still be the original character. In \eqref{eq:trivialslot} cancellation of the six-cycle determinants removes the extra factors and leaves $\chi(g)$ unchanged. This calculation supplies no ordinary constraint forcing $\chi(g)$ to be one.

For unrestricted varying characteristic, Corollary~\ref{cor:varprom} gives an equivalent question with two output equations on a constructed family. The large-prime-power issue in passing from that formulation to one product is separate from the problem of eliminating the product itself. Neither issue is settled in general by the present reductions.

\end{document}